\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Zero Lyapunov exponents for quasiperiodic tori of the cubic wave equation on the two-torus},
 pdfsubject={Hamiltonian partial differential equations and KAM theory}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\TT}{\mathbb T}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathcal N}

\newcommand{\LL}{\mathcal L}

\newcommand{\PP}{\mathcal P}
\newcommand{\DD}{\mathcal D}

\newcommand{\ve}{\varepsilon}

\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\spec}{\operatorname{spec}}

\newcommand{\tr}{\mathsf T}
\newcommand{\w}{\omega}
\newcommand{\lam}{\lambda}

\newcommand{\br}[2]{\{#1,#2\}}

\newcommand{\sm}{\sigma_m}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\bL}{\mathrm L}
\newcommand{\ho}{\mathcal H_{\rm en}}

\newcommand{\ZZo}{J_{\rm o}}
\newcommand{\ZZe}{J_{\rm e}}
\newcommand{\NO}{\mathcal N_{\rm o}}
\newcommand{\NE}{\mathcal N_{\rm e}}

\newcommand{\tuv}{\mathcal U}

\begin{document}
\title[Zero Lyapunov exponents for wave tori]{Zero Lyapunov exponents for quasiperiodic tori of the cubic wave equation on the two-torus}
\author[G. Shi]{Guanghua Shi}
\address{College of Mathematics and Statistics, Hunan Normal University, Changsha, 410081, China}
\email{shigh2016@163.com}
\date{}
\begin{abstract}
We study a real cubic wave equation on the two-dimensional torus with
an even Fourier multiplier supported on finitely many pairs of modes.
For each fixed number of frequencies we construct small perturbations
of superpositions of traveling waves for a set of parameters of
asymptotically full measure. For two or more waves the chosen vectors include the coordinate
basis, have odd coordinate sum and lie in a common open half-plane. We retain a time-dependent
Hermitian normal block and eliminate both pure quadratic terms
by a homological equation on a product lattice. A conditional
Green function estimate uses translated spectra at low spatial frequencies
and separation on a projected cone at high frequencies. The spatial
constant mode has zero bare frequency and is treated in a second,
linear iteration. The full variational flow in the energy space grows
at most linearly in both time directions. A nondegenerate tangential
shear gives a matching lower bound in operator norm, while all
Lyapunov exponents vanish.
\end{abstract}
\maketitle

\section{Introduction and main result}\label{sec:intro}

On $\TT^2=(\RR/2\pi\ZZ)^2$, with normalized Haar measure, consider the
real equation
\begin{equation}\label{wave}
 u_{tt}-\Delta u+M_\xi u+\ve u^3=0,\qquad 0<\ve<1.
\end{equation}
We ask whether one can continue a superposition of linear traveling
waves so that exponential growth is excluded for \emph{all} solutions
of the variational equation. The distinction between continuing the
waves and controlling the variational flow is important. Inverting a
linearized operator on a space of quasiperiodic functions does not by
itself estimate the Cauchy evolution. Even
$(\w\cdot\partial_\theta)^2-1$ has a bounded Fourier inverse, whereas
$v_{tt}-v=0$ has an exponentially growing solution.

\subsection{Parameters and modes}
Fix an integer $n\ge2$. Let $S=\{p_1,\ldots,p_n\}\subset\ZZ^2$ be a set
of distinct vectors satisfying
\begin{equation}\label{selection}
 \begin{gathered}
 p_1=(1,0),\quad p_2=(0,1),\quad p_{a1}+p_{a2}\equiv1\pmod{2},\\
 \exists\, c\in\RR^2\quad |c|<1/2,\qquad
                 \min_{1\le a\le n}c\cdot p_a>0 .
 \end{gathered}
\end{equation}
The norm $|\cdot|$ on Euclidean vectors is the Euclidean norm.
For instance, take $p_a=(1,2(a-2))$ for $3\le a\le n$ and
$c=(1/4,1/4)$. In particular $S\cap(-S)=\varnothing$. For
$\xi\in\Xi=[1,2]^n$ let
\begin{equation}\label{multiplier}
 \widehat{M_\xi u}(j)=m_j(\xi)\widehat u(j),\qquad
 m_j(\xi)=\begin{cases}
 \xi_a & j=\pm p_a,\\
 0 & j\notin S\cup(-S).
 \end{cases}
\end{equation}
Put $\rho_a=(|p_a|^2+\xi_a)^{1/2}$. Fix positive numbers $a_1,\ldots,a_n$
independently of $\ve$ and set
\begin{equation}\label{principal}
 U_0(\theta,x)=\sum_{a=1}^n a_a\cos(p_a\cdot x-\theta_a),
 \qquad Pk=\sum_{a=1}^n p_a k_a .
\end{equation}
We use $\av j=(1+|j|^2)^{1/2}$. The notation $\|\cdot\|^{\bL}$
denotes a supremum norm plus the Lipschitz seminorm on the indicated
parameter set. In particular the seminorm on a compact set $E$ is
$\sup_{\xi\ne\eta\in E}\|f(\xi)-f(\eta)\|/|\xi-\eta|$.
For functions of $(\theta,x)$, write
\[
 \|U\|_{\mathcal A_h}=
   \sum_{k\in\ZZ^n,\,j\in\ZZ^2}|\widehat U(k,j)|e^{h(|k|_1+|j|_1)}.
\]
Denote the real energy space by $\ho=H^1(\TT^2)\times L^2(\TT^2)$.
We measure stability by the exponential growth rates in this space.

\begin{theorem}\label{thm:main}
For the data in \eqref{selection}--\eqref{principal} there are
$h,C,\ve_0>0$ such that for $0<\ve<\ve_0$ there is a compact set
$\Xi_\ve\subset\Xi$ with
\begin{equation}\label{measure}
 |\Xi\setminus\Xi_\ve|\le C|\log\ve|^{-1}.
\end{equation}
There are maps $\w_*:\Xi_\ve\to\RR^n$ and
$U:\Xi_\ve\to\mathcal A_h$ with $U$ real for real arguments and
\begin{equation}\label{approx}
 |\w_*-\rho|^{\bL}+\|U-U_0\|_{\mathcal A_h}^{\bL}\le C\ve^{3/4}.
\end{equation}
For each such parameter the following properties hold.
\begin{enumerate}
\item The map $\theta\mapsto (U(\theta),\partial_{\w_*}U(\theta))$
is an analytic embedding into $\ho$, where
$\partial_\w=\w\cdot\partial_\theta$. The solution through this
point is given by $u(t,x)=U(\theta+\w_*t,x)$. Moreover
\[
 \begin{gathered}
 |\w_*\cdot k|\ge |\log\ve|^{-1}\av k^{-6n-10}
       \quad(0\ne k\in\ZZ^n),\\
 U(\theta+P^\tr\beta,x)=U(\theta,x-\beta)\quad(\beta\in\TT^2).
 \end{gathered}
\]
\item Let $\tuv(t,s)$ be the Cauchy evolution of
\begin{equation}\label{var}
 v_{tt}-\Delta v+M_\xi v+3\ve U(\theta+\w_*t,x)^2v=0 .
\end{equation}
For all real $s,t$ and all phases,
\begin{equation}\label{linearbound}
 c_\ve(1+|t-s|)\le \|\tuv(t,s)\|_{\mathcal L(\ho)}
       \le C_\ve(1+|t-s|).
\end{equation}
Consequently for every $0\ne v_{\rm in}\in\ho$,
\[
 \lim_{t\to\pm\infty}|t|^{-1}\log\|\tuv(t,0)v_{\rm in}\|_{\ho}=0 .
\]
\end{enumerate}
The positive constants $C_\ve,c_\ve$ are uniform on $\Xi_\ve$ for fixed $\ve$.
All thresholds may depend on $n$, the selected vectors and the amplitudes.
\end{theorem}

Here linear stability means vanishing Lyapunov exponents. Estimate
\eqref{linearbound} allows a tangential shear. We show in Proposition~\ref{prop:twist} and \eqref{sharp} that this
shear produces linear growth in operator norm. Reducibility of the
normal equations to constant coefficients and nonlinear orbital
stability are outside the scope of this result. Only one direction of
each pair $\pm p_a$ is excited in the complex canonical variables.
Perturbations in the opposite direction are included in \eqref{var}.
We also explain the one-frequency case with $S=\{(1,0)\}$ at the end
of the proof.

\subsection{Relation with previous work}
Craig and Wayne \cite{CW} used a Newton scheme to construct periodic
solutions of nonlinear wave equations. Bourgain developed multiscale
Green function methods for quasiperiodic solutions of Hamiltonian PDEs
\cite{B98,B05}. Chapter~20 of \cite{B05} treats wave equations with a
finite set of external frequencies. For an account of the linearized
embedding equation and the separation of singular sites see
\cite[Chs.~1 and 2]{BB20}. Berti and Bolle \cite{BB12,BB20} also
treat multidimensional wave equations with multiplication potentials.
Wang \cite{W} studied a multidimensional equation with a mass term
and no external frequency parameters. In \eqref{multiplier} the
potential is a Fourier multiplier with one independent parameter for
each selected direction. Its value at the origin vanishes.
Chen and Geng \cite{CG} proved a stability theorem for higher dimensional
waves with the nonlocal nonlinearity $(\int u^2)u$ and treated higher dimensional
Kirchhoff equations in \cite{CG22}. The local cubic
in \eqref{wave} couples different spatial modes by convolution.

We use the normal form strategy of He, Shi, Shi and Yuan
\cite{HSSY}, abbreviated HSSY, who established a finite-dimensional
persistence and stability theorem. They retain a Hermitian mixed
quadratic term and eliminate the other two quadratic terms. The
resulting homogeneous normal flow preserves a Hilbert norm. Implementing
this strategy here requires estimates uniform in the number of normal
modes. We prove these estimates below. There is also a separate
regularity issue because the Hilbert norm preserved by the normal flow
corresponds to a weaker topology than $\ho$.

To see the obstruction to a uniform difference condition already at
the initial step, take $k=(1,-1,0,\ldots,0)$ and $q=Pk$. Since
$|\rho\cdot k|<|q|$, there is a unit vector $e$ with
$e\cdot q=\rho\cdot k$. Choose $i_N=Ne+O(1)$ of odd coordinate sum by
rounding and adjusting one component, and put $j_N=i_N+q$. Both are
normal for large $N$. The momentum rule for the mixed term is
$j_N-i_N=Pk$, yet
\[
 \rho\cdot k+|i_N|-|j_N|\longrightarrow0.
\]
In particular a positive lower bound depending only on $k$ is
impossible. We impose spectral exclusions on single frequencies and
on sums of two frequencies.

\subsection{Structure of the proof}
Sections~\ref{sec:ham} and \ref{sec:linear} derive the two homological
operators. Two components of the angles can be removed from their
Fourier indices by translation symmetry. In the remaining $n-2$
directions, the low spatial modes can have many near resonances.
Section~\ref{sec:parameters} uses two-point estimates along rays in
frequency space. Section~\ref{sec:green} counts translated local spectra
at low spatial modes and uses the geometry of a cone in three dimensions
at high modes. Section~\ref{sec:inverse} lifts the equation for pairs to
two independent time indices and controls the infinite spatial tail.
Section~\ref{sec:odd} constructs the torus in an invariant subspace.
Section~\ref{sec:even} treats the complementary variational equation,
including the constant mode. Section~\ref{sec:stability} solves a limiting
inhomogeneous equation and proves the energy estimate.

\section{Hamiltonian coordinates and analytic estimates}\label{sec:ham}

\subsection{An invariant subspace and its complement}
Let $\ZZo$ and $\ZZe$ consist of the spatial indices $j$ for which
$j_1+j_2$ is odd and even, respectively. These are the two eigenspaces
in Fourier coordinates of translation by $\pi(1,1)$. We use the terms
odd and even only in this sense. The odd subspace is invariant for
\eqref{wave}, since a product of three odd functions is odd. Along any
odd solution the linearized potential is even. Hence \eqref{var} splits
into two invariant equations. The constant mode belongs to the even
equation. We first construct the torus in the odd subspace.

For $j\in\ZZo$ set $\Omega_j=(|j|^2+m_j)^{1/2}$, and write $p=u_t$.
The energy and complex coordinates are
\begin{align*}
 H_{\rm ph}(u,p)&=\tfrac12\int(p^2+|\nabla u|^2+uM_\xi u)\,\dd x
                      +\tfrac{\ve}{4}\int u^4\,\dd x,\\
 Z_j&=2^{-1/2}\big(\sqrt{\Omega_j}\,\widehat u_j
                       +\ii\,\widehat p_j/\sqrt{\Omega_j}\big),\\
 \widehat u_j&=\frac{Z_j+\bar Z_{-j}}{\sqrt{2\Omega_j}},\qquad
 \widehat p_j=-\ii\sqrt{\Omega_j/2}\,(Z_j-\bar Z_{-j}).
\end{align*}
All spatial integrals use normalized measure. Reality of $(u,p)$
leaves the complex coordinates $Z_j$ independent, including the pair
$Z_j,Z_{-j}$. The symplectic form is the differential of
$-\operatorname{Im}\sum_j\bar Z_j\dd Z_j$. We write
$\iota_{X_H}\mathfrak s=-\dd H$ for this form $\mathfrak s$.
Then $\ii\dot Z_j=H_{\bar Z_j}$ and the free Hamiltonian is
$\sum_j\Omega_j|Z_j|^2$. The change of variables is an isomorphism
from the odd energy space to the real space underlying $h^{1/2}$, where
\[
 h^p(J)=\{z:\|z\|_p^2=\sum_{j\in J}\av j^{2p}|z_j|^2<\infty\}.
\]
Indeed the two cross terms in the weighted norm cancel upon summing
over $j,-j$, and $\Omega_j\asymp\av j$ on $\ZZo$.

Put $\NO=\ZZo\setminus S$ and use the chart
\begin{equation}\label{chart}
 Z_{p_a}=\sqrt{I_a+y_a}\,e^{-\ii\theta_a},\qquad
 I_a=\rho_a a_a^2/2,\qquad Z_j=z_j\quad(j\in\NO).
\end{equation}
In particular each $-p_a$ remains a normal mode with
$\Omega_{-p_a}=\rho_a$. The pullback of the primitive differs from
$\sum_a y_a\dd\theta_a-\operatorname{Im}\sum_{j\in\NO}\bar z_j\dd z_j$
by a closed form. We have $\dot\theta=H_y$, $\dot y=-H_\theta$.
After removal of a constant the initial Hamiltonian is
\begin{equation}\label{h0}
 H_0=\rho\cdot y+\sum_{j\in\NO}\Omega_j|z_j|^2+
              \tfrac{\ve}{4}\int u(\theta,y,z,\bar z;x)^4\,\dd x .
\end{equation}
In these variables $(y,z)=0$ gives $U_0$ in \eqref{principal}.
The parameter change $\xi\mapsto\rho$ is bi-Lipschitz on $\Xi$.
We use $\rho$ as parameter until the final measure estimate.

\subsection{Momentum and an analytic coefficient norm}
Spatial translation by $\beta$ acts on the chart by
$\theta\mapsto\theta+P^\tr\beta$ and $z_j\mapsto e^{-\ii j\cdot\beta}z_j$.
Complexify by treating $z$ and $\bar z$ as independent, with $z_j^+=z_j$,
$z_j^-=\bar z_j$. In an invariant Hamiltonian a nonzero coefficient of
$e^{\ii k\cdot\theta}y^\alpha z_{j_1}^{\delta_1}\cdots z_{j_q}^{\delta_q}$
satisfies
\begin{equation}\label{mom}
 Pk=\sum_{a=1}^q\delta_a j_a,\qquad \delta_a\in\{1,-1\}.
\end{equation}
Here $k=(k',k'')\in\ZZ^2\times\ZZ^r$, $r=n-2$, with
$\ZZ^0=\{0\}$. The map $k\mapsto(Pk,k'')$ is an integral isomorphism.
Thus $|k|_*:=|Pk|_1+|k''|_1$ is equivalent to $|k|_1$. For geometric
interpretation the strip of width $s$ means the complex torus where
$|k\cdot\operatorname{Im}\theta|<s|k|_*$ for all $k\ne0$.
The corresponding Fourier weight is $e^{s|k|_*}$.

Expand an analytic perturbation $V$ in the monomials above, with
coefficients $V_{k,\alpha,\delta,\boldsymbol j}$ symmetric in the
ordered pairs $(\delta_a,j_a)$. The expansion sums over all ordered
tuples, with multiplicities absorbed into these coefficients. At
radius $R$ define
\begin{equation}\label{coeff}
 \begin{split}
 \|V\|_{s,R}
  =\sum_{k,\alpha,q,\delta} e^{s|k|_*}R^{2|\alpha|+q}
  \sup_{\boldsymbol j}
  \left( |V_{k,\alpha,\delta,\boldsymbol j}|
                  \prod_{a=1}^q\av{j_a}^{1/2}\right).
 \end{split}
\end{equation}
Empty products equal one. The weight of $y$ is two and that of
each of $z,\bar z$ is one. The notation $\|V\|_{s,R}^{\bL}$ takes the
supremum and the two-point seminorm of this Banach space valued map.
Projections onto subsets of monomials have norm at most one if they
respect the symmetry. The free normal Hamiltonian is kept outside
this norm.

Take $0<s_0\le1$ and $0<R_0<1$ with $R_0^2<\frac12\min_{a,\rho}I_a$.
Then the last term in \eqref{h0} is at most $C\ve$ in
$\|\cdot\|_{s_0,R_0}^{\bL}$. Indeed the binomial series in $y_a/I_a$
is absolutely summable, also after one parameter derivative. At most
four tangential factors occur, so only finitely many angular harmonics
occur before expanding in $y$. Each normal factor contributes
$(2\Omega_j)^{-1/2}$, bounded after multiplication by $\av j^{1/2}$.
The spatial integral imposes \eqref{mom} and has absolute value at most
one on a product of Fourier characters. These bounds include the
parameter-dependent modes $-p_a$.

\begin{lemma}[Analytic calculus]\label{lem:calc}
Assume \eqref{mom} and keep $R$ in $[R_0/2,R_0]$. Products satisfy the
algebra bound in \eqref{coeff}. For
$\br VF=\dd V[X_F]$, let $\ad_F V=\br VF$. If the widths and radii
remain positive with $R-h\ge R_0/2$, then
\begin{align}
 \|\br VF\|_{s-h,R-h}^{\bL}
  &\le Ch^{-2}\|V\|_{s,R}^{\bL}\|F\|_{s,R}^{\bL},\label{bracket}\\
 \|\ad_F^q V\|_{s-h,R-h}^{\bL}
  &\le (Cq h^{-2}\|F\|_{s,R}^{\bL})^q\|V\|_{s,R}^{\bL},
       \qquad q\ge1 .\label{iterated}
\end{align}
In particular the Lie series converges if $C h^{-2}\|F\|_{s,R}^{\bL}$
is small enough. On any strictly smaller strip these coefficients
define analytic Hamiltonians and analytic perturbation vector fields
on small balls of $\RR^n\times h^p$, $p>2$, after complexification.
\end{lemma}

\begin{proof}
Multiplication concatenates the normal tuples, convolves $k,\alpha$
and then averages over permutations. Taking the supremum in each
ordered tuple before this average gives the product bound by the
triangle inequality. With column gradients the bracket is
\[
 V_\theta^\tr F_y-V_y^\tr F_\theta
       -\ii\sum_j(V_{z_j}F_{\bar z_j}-V_{\bar z_j}F_{z_j}).
\]
An angular derivative costs at most $C/h$ since
$\sup_k |k|e^{-h|k|_*}\le C/h$. A derivative in $y$ or a marked
normal slot removes two or one radius powers. The factor from marking
is bounded by the total weight $d=2|\alpha|+q$, and
$d(1-h/R)^{d-1}\le C R/h$. Constants may use the lower bound for $R$.
For a normal contraction fix the split of the Fourier index, the
external tuples and the signs of the marked slots. The contracted
index is uniquely given by \eqref{mom} in the first factor. If it fails
the constraint in the other factor the term vanishes. The unused
weight is $\av j^{-1}\le1$. Thus the sum over the contracted index
costs no dimension factor. The signs cancel in the total momentum.
The two-point identity for products proves the same bounds with the
superscript $\bL$.

In iterating the bracket, evaluate derivatives of $F$ with a fixed
margin $h/2$. For the other factor use $q$ successive losses of
$h/(2q)$ starting at $(s-h/2,R-h/2)$. This gives \eqref{iterated}.
Use $q!\ge(q/e)^q$ for convergence. The argument works coefficientwise
also for infinite tuples since only finitely many normal slots occur
at each degree, and the scalar convolutions converge absolutely.

For the analytic realization, put $u_j=|z_j|+|\bar z_j|$ in the
complexification. Then $\|u\|_{\ell^1}\le C_p\|u\|_p$. In a normal
derivative the output index is a signed sum of $Pk$ and the remaining
indices. Its $p$-weight is bounded by
\[
 C_p(1+q)^p\big(\av{Pk}^p+\sum_{\text{remaining }a}\av{j_a}^p\big).
\]
Young's inequality places one input in $\ell^2$ and the rest in
$\ell^1$, using the weighted input for the corresponding summand.
For a single normal slot the output index is fixed by $k$ alone.
The factor $\av{Pk}^p$ costs an arbitrarily small strip loss.
Take the ball small enough to absorb $C_p^q$ and the polynomial in
$q$ by the radius weight. The same argument with no output gives the
scalar and tangential estimates. Absolute convergence on smaller
balls gives analyticity, also for differences of parameters.
\end{proof}

\subsection{The normal form retained at each step}
For real angles $B^*=B$. We write
\begin{align}
 H&=e+N+R_{\rm low}+P_{\ge3},\label{split}\\
 N&=\w\cdot y+\bar z^\tr A(\theta)z,\qquad A=\Omega+B(\theta).
 \notag
\end{align}
Here $P_{\ge3}$ contains weights at least three. The low part contains
the zero-mean scalar, the normal linear terms, the terms linear in
$y$, and the two pure normal quadratic terms. The scalar mean is added
to $e$, and all mixed quadratic terms are assigned to $B$.
At the initial step $\w=\rho$ and the entire perturbative term
linear in $y$ is placed in $R_{\rm low}$. Let $\Pi_0,\Pi_1,\Pi_y,\Pi_2$
select the four low types just listed, and $\Pi_{\rm mix}$ the mixed
quadratic type. For real functions the linear and pure quadratic
parts are represented by
\[
 \bar z^\tr f+\text{c.c.},\qquad
 \tfrac12\bar z^\tr X\bar z+\text{c.c.},\qquad X=X^\tr .
\]
The abbreviation c.c.\ means the complex conjugate on the real domain,
extended analytically. For such terms the coefficients of the same
type in $\br NF$ are obtained by applying $-\ii$ times, respectively,
\begin{equation}\label{hom}
 \LL_1 f=-\ii\partial_\w f+Af,\qquad
 \LL X=-\ii\partial_\w X+AX+XA^\tr .
\end{equation}
Indeed $-\w\cdot F_\theta$ gives the angular derivative. The two
normal contractions in the quadratic term yield $AX$ and $XA^\tr$ by
symmetry. This computation fixes both the sign of the time derivative
and the transpose in the pair equation.

\section{The two Fourier operators}\label{sec:linear}

\subsection{Removing two angle indices}
Use either of two normal sets $\NN$. On $\NO$ we use the frequencies
of Section~\ref{sec:ham}. On $\NE=\ZZe$ we shall take
\begin{equation}\label{evenfreq}
 \Omega_j=|j|\quad(j\ne0),\qquad \Omega_0=m_0\mu,\qquad
 m_0^2=\tfrac32\sum_{a=1}^n a_a^2,\qquad \mu=\sqrt\ve .
\end{equation}
The latter choice is a splitting of the variational equation justified
in Section~\ref{sec:even}. In either case $\Omega$ is fixed during
the iteration, and the mixed block $B$ changes.

For $\w'=(\w_1,\w_2)$ and $\lam_a=\w_a-\w'\cdot p_a$,
$3\le a\le n$, the scalar product is
$\w\cdot k=\w'\cdot Pk+\lam\cdot k''$. The coefficient of $B_{ij}$
satisfies $Pk=j-i$. The coefficient of $f_i$ satisfies $Pk=-i$
and that of $X_{ij}$ satisfies $Pk=-i-j$. Consequently in each case
the first two components of $k$ are determined by the spatial indices
and $k''$. We relabel the coefficients by the remaining index
$\ell=k''$. Write $b_{ij}(\ell)$ for the coefficients of $B$, suppressing
the step index, and use $f_i(\ell)$ and $X_{ij}(\ell)$ similarly.
These are exact bijections on the indicated momentum classes.

With $d_i=\Omega_i-\w'\cdot i$, the matrix of $\LL_1$ on
$\NN\times\ZZ^r$ becomes
\begin{equation}\label{K}
 K_{(i,\ell),(j,h)}
  =(\lam\cdot\ell+d_i)\delta_{ij}\delta_{\ell h}
    +b_{ij}(\ell-h).
\end{equation}
Here $b_{ij}(\ell)=\overline{b_{ji}(-\ell)}$. The diagonal is real
and the convolution is bounded, hence $K$ is self-adjoint on the
maximal domain of the diagonal. For the pair problem we use $k\in\ZZ^r$
as the remaining index and obtain
\begin{equation}\label{L}
 \begin{split}
 (\LL X)_{ij}(k)
 &= (\lam\cdot k+d_i+d_j)X_{ij}(k)\\
 &\quad+\sum_{l,h}\big(b_{il}(h)X_{lj}(k-h)
                      +X_{il}(k-h)b_{jl}(h)\big).
 \end{split}
\end{equation}
In \eqref{L} the time index is shared between the two factors.
For $N\ge1$, $\Pi_N$ restricts $|j|_\infty,|\ell|_\infty\le N$
in \eqref{K}. Define
\begin{equation}\label{tensor}
 K_N=\Pi_NK|_{\operatorname{ran}\Pi_N},\qquad
 T_N=K_N\otimes I+I\otimes K_N,\qquad
 \Pi_N^{(2)}=\Pi_N\otimes\Pi_N .
\end{equation}
The product contains two independent time indices. The passage back
to \eqref{L} will require control of its boundary. In particular
$T_N$ is not a direct compression of \eqref{L}.

\subsection{Norms and mapping properties}
For relabeled arrays define
\begin{align}
 |f|_{s,1}&=\sum_{j,\ell}e^{s(|j|_1+|\ell|_1)}\av j^{1/2}|f_j(\ell)|,
       \label{one}\\
 |b|_{s,-}&=\sum_{q,\ell}e^{s(|q|_1+|\ell|_1)}
       \sup_{j-i=q}\sqrt{\av i\av j}\,|b_{ij}(\ell)|,\label{minus}\\
 |X|_{s,+}&=\sum_{q,\ell}e^{s(|q|_1+|\ell|_1)}
       \sup_{i+j=q}\sqrt{\av i\av j}\,|X_{ij}(\ell)|.\label{plus}
\end{align}
We use these norms also on the original coefficients. Symmetric
tensors of weights one and two in \eqref{coeff} give exactly these
weights, up to bounded radius factors and the symmetrization constants.
For matrices on a lattice define
\[
 [D]_s=\max\left\{\sup_x\sum_y e^{s|x-y|_1}|D_{xy}|,
                 \sup_y\sum_x e^{s|x-y|_1}|D_{xy}|\right\}.
\]
The superscript $(2)$ denotes the corresponding norm on the product
lattice. Both are submultiplicative. If $W_{(j,\ell)}=\av j^{1/2}$
and $K^{\rm off}_{(i,\ell),(j,h)}=b_{ij}(\ell-h)$, including its
diagonal entries, then $[WK^{\rm off}W]_s\le |b|_{s,-}$.
In particular $K^{\rm off}$ is bounded on $\ell^2$ by the Schur test.

\begin{lemma}\label{lem:matrix}
Matrix composition respecting the momentum classes has the product
bound in \eqref{minus}--\eqref{plus}. A conjugate-linear term uses
the plus norm. The mixed block acting on a single coefficient in
\eqref{one} costs at most $|b|_{s,-}$. For any fixed $p\ge0$ and $0<h<s$,
on the angular strip of width $s-h$ each block of finite norm maps
$h^p$ boundedly to $h^{p+1}$ with bound $C_p h^{-C_p}$ times its norm.
Both multiplication on the left by $\Omega$ and multiplication on
the right by $\Omega$ give bounded maps on $h^p$ after this loss.
The estimates also hold with parameter differences.
\end{lemma}
\begin{proof}
For the first convolution in \eqref{L}, prescribe $l-i$ and $h$.
The index $l$ is then fixed, and the second coefficient has displacement
$l+j=(i+j)+(l-i)$ and time index $k-h$. The two spatial weights cancel
except for a factor $\av l^{-1}$. Taking the supremum for each output
displacement, then summing, proves the bound. The other compositions
follow by adding or subtracting the two displacements according to
whether an input is conjugated. For instance the product of a plus
block and a conjugated plus block is mixed, with $j-i=(l+j)-(i+l)$.
Reflection of the time index preserves the exponential weight. For
\eqref{one}, sum the column estimate with
$|i|_1\le |i-l|_1+|l|_1$.

For a fixed displacement $q$ and time index the matrix is a weighted
partial permutation. The relevant norm ratio is bounded by
\[
 \frac{\av i^{p+1}}{\av j^p\sqrt{\av i\av j}}
 =\left(\frac{\av i}{\av j}\right)^{p+1/2}
 \le C_p\av q^{p+1/2}.
\]
Inserting $\Omega_i$ or $\Omega_j$ in an $h^p$ to $h^p$ estimate
gives the powers $p+1/2$ or $p-1/2$ of the same ratio. The reciprocal
ratio is also bounded by $C\av q$. The spare exponential absorbs these
powers. All bounds hold for differences by the product rule and
$|\Omega_j|^{\bL}\le C\av j$.
\end{proof}

\subsection{Scales and inductive assumptions}
For $L=\log(1/\mu)$, $\gamma=L^{-1}$, use the scales
\begin{equation}\label{sc}
 L_m=(3/2)^m L,\quad \sigma_m=\frac{\sigma_*}{(m+1)^2},\quad
 N_m=\lceil K_* L_m/\sigma_m\rceil,\qquad m\ge0 .
\end{equation}
Take $\sigma_*>0$ small enough that
$100\sum_{m\ge0}\sigma_m<\min(s_0,R_0)/2$. Set
$s_{m+1}=s_m-100\sigma_m$, $R_{m+1}=R_m-100\sigma_m$.
The even iteration uses its own positive starting width and a
correspondingly small $\sigma_*$. The constant $K_*$ is fixed large
as in Section~\ref{sec:inverse}, independently of $\ve$. Throughout,
$C$ denotes a finite constant depending only on fixed data, possibly
different at each occurrence.

Each odd step starts on a compact subset of the initial $\rho$-box,
with data $\w_m,b_m$. On the smaller retained set it produces the
next data. We shall prove
\begin{equation}\label{ind}
 \begin{split}
 |\w_m-\rho|^{\bL}+|b_m|_{s_m,-}^{\bL}
       &\le e^{-1.4L},\\
 |\w_{m+1}-\w_m|^{\bL}+|b_{m+1}-b_m|_{s_{m+1},-}^{\bL}
       &\le e^{-1.55L_m}.
 \end{split}
\end{equation}
Bounds comparing different steps are on the smaller parameter set.
In the even problem $\w_m=\w_*$ is fixed, the first bound holds,
$|b_m|_{s_m,-}^{\bL}\le C\mu^{3/2}$, and $e^{-0.6L_m}$ suffices
in the second bound. Sections~\ref{sec:parameters}--\ref{sec:inverse}
are conditional on these estimates through the current step only.
Sections~\ref{sec:odd} and \ref{sec:even} verify them without using
estimates on future sets.

\section{Excluding parameters}\label{sec:parameters}

All measure estimates in this section are in the fixed $\rho$-box.
The first bound in \eqref{ind} gives, on each current set,
\begin{equation}\label{bilip}
 (1-e^{-1.4L})|\rho-\tilde\rho|\le
 |\w_m(\rho)-\w_m(\tilde\rho)|\le
 (1+e^{-1.4L})|\rho-\tilde\rho|.
\end{equation}
In particular we may work in the image, using $\w=\w_m$ as parameter.
The inverse has a uniform Lipschitz constant. The measure of the
preimage of a measurable subset of this compact image is bounded by
a constant times its measure, by covering with cubes. The same holds
for the limiting map whenever \eqref{ind} holds for all $m$.

\subsection{Arithmetic conditions}
Put $\tau=6n+10$, $T=2\tau$, $\gamma_m=\gamma(1+2^{-m})$,
$v=(\w',-\lam)$ and $J=\diag(1,1,-1)$. For
$p=(p_x,p_t)\in\ZZ^2\times\ZZ^r$ let $U_p=(p_x,v\cdot p)\in\RR^3$.
This local notation for a projected vector will be used only in this
section and the Green function argument. Retain at step $m$ the
parameters satisfying
\begin{align}
 |\w\cdot k|&\ge\gamma_m\av k^{-\tau}
                              &&(0\ne k\in\ZZ^n),\label{dc}\\
 |U_p^\tr J U_p|&\ge\gamma_m^2\av p^{-T}
                              &&(0\ne p\in\ZZ^n),\label{single}\\
 |(U_p\times U_q)^\tr J(U_p\times U_q)|
       &\ge\gamma_m^2\av{(p,q)}^{-T} .\label{double}
\end{align}
In \eqref{double}, $p,q$ range over linearly independent integer vectors
with $(p_x,q_x)\ne(0,0)$. In particular \eqref{dc} implies
\begin{equation}\label{time-dc}
 |\lam\cdot h|\ge c_0\gamma\av h^{-\tau}\qquad
             (0\ne h\in\ZZ^r)
\end{equation}
by taking $k''=h$ and $Pk=0$. The constant $c_0>0$ can depend on $S$.

\begin{lemma}\label{lem:arithmetic}
The sum of the measures newly removed by
\eqref{dc}--\eqref{double} over all odd steps is $O(\gamma)$.
Their limits hold with $\gamma$ in place of $\gamma_m$.
\end{lemma}
\begin{proof}
All frequency images lie in a fixed ball. The first condition removes
a slab of thickness at most $C\gamma\av k^{-\tau}/|k|$.
The linear change $\w\mapsto v$ is invertible with fixed determinant
in modulus. The two remaining polynomials before taking absolute
values are
\[
 |p_x|^2-(v\cdot p)^2,\qquad
 |(v\cdot q)p_x-(v\cdot p)q_x|^2-\det(p_x,q_x)^2 .
\]
For the first select a coordinate with $p_j\ne0$. For the second, the
matrix of the linear map in the squared norm has a nonzero integer
column. Otherwise $q_j p_x=p_j q_x$ for every $j$, contradicting
independence and the spatial restriction. Thus each polynomial is
quadratic in some coordinate with leading coefficient of modulus at
least one. Completing the square shows that
$|\alpha t^2+\beta t+\delta|<u$, $|\alpha|\ge1$, occupies length
at most $C\sqrt u$. Slicing a fixed ball and using \eqref{bilip}
bounds the removed measures for each index by
$C\gamma\av p^{-\tau}$ and $C\gamma\av{(p,q)}^{-\tau}$, respectively.
Summation proves the initial estimate.

At a later step $m\ge1$ set $N=N_{m-1}$. For indices of length at
most $N$, including the combined length for pairs, the Lipschitz
constant of each polynomial in the frequency is at most
$C(1+N)^4$. For $L$ large we have uniformly in $m$
\[
 C(1+N)^4 e^{-1.55L_{m-1}}
 <c_1\gamma^2 2^{-m}(1+N)^{-T}
\]
with any fixed $c_1>0$, by \eqref{sc}. The right side for a small
$c_1$ is bounded by the decrease in every applicable threshold.
These indices therefore require no further exclusion. For larger
indices the preceding summation costs at most
$C\gamma N^{2n-\tau}$. This is summable in $m$. On the intersection
the bounds pass to the limit for each integer index.
\end{proof}

\subsection{Spectral gaps at the current scale}
Choose the integer $b$ as in \eqref{gr:choice} below. In particular
$b>2n+\tau+4$. The exponent $b$ is distinct from the coefficient
array $b_m$. At $N=N_m$ in the odd sector impose
\begin{equation}\label{gap}
 \dist(0,\spec K_N)\ge N^{-b},\qquad
 \dist(0,\spec T_N)\ge N^{-b}.
\end{equation}
For the even sector start on the limiting odd set. Use
\eqref{dc}--\eqref{double} with the limiting constant $\gamma$,
with no new arithmetic conditions. When $\mu\ge N^{-b}$ require
\begin{equation}\label{evgap}
 \dist(0,\spec T_N)\ge N^{-2b}.
\end{equation}
When $\mu<N^{-b}$ require
\begin{equation}\label{smallevgap}
 |\lam\cdot(\ell+h)+d_i+d_j|\ge N^{-b}
 \qquad\big((i,j)\ne(0,0)\big)
\end{equation}
on the product box. We do not impose a single-index gap in the even
sector.

\begin{lemma}[Two-point estimates on shifted rays]\label{lem:gaps}
For either sector the loss at step $m$ from the stated spectral
conditions is at most $C N_m^{2n-b}$. Its sum is $O(\gamma)$.
\end{lemma}
\begin{proof}
Write the actual frequency as $\w=P^\tr c+t\nu$ with
$|\nu|=1$, $t>0$ and $c$ from \eqref{selection}. On all the images
under consideration $0<c_2\le t\le C_2$, by the first two components
of the initial box. Along each ray $\lam/t$ is constant since
$\w\mapsto\lam$ annihilates $P^\tr c$.
For an ordinary spatial mode with $\Omega_j=|j|>0$,
\[
 \frac{d_j}{t}=\frac{|j|-c\cdot j}{t}-\nu'\cdot j ,
 \qquad |j|-c\cdot j\ge |j|/2 .
\]
For the exceptional odd normals $j=-p_a$,
\[
 \frac{d_{-p_a}}{t}=
 \frac{2c\cdot p_a}{t}+\nu_a+\nu'\cdot p_a+
                      \frac{\rho_a-\w_a}{t}.
\]
The last term has two-point seminorm $O(e^{-1.4L})$ on the ray
by \eqref{bilip} and \eqref{ind}. This is where the half-plane
assumption on the selected modes enters. The convolution divided by
$t$ has the same small Lipschitz bound in operator norm by the Schur
estimate. Thus for any two retained points $t_1<t_2$ on the ray,
as Hermitian forms,
\[
 t_1^{-1}K_N(t_1)-t_2^{-1}K_N(t_2)
       \ \ge\ c_3(t_2-t_1)I .
\]
The tensor sum satisfies this inequality as well. The comparison
requires only the two endpoints, so it applies across gaps of the
parameter set. By the min--max principle each ordered eigenvalue of
the divided matrix decreases by at least $c_3(t_2-t_1)$. The set
where the corresponding undivided eigenvalue has modulus less than
$N^{-b}$ has diameter at most $CN^{-b}$ on each ray. The dimensions
are at most $CN^n$ and $CN^{2n}$. Use polar integration, whose
Jacobian is bounded here, and \eqref{bilip}.

In the even sector $d_0/t=m_0\mu/t$. The divided convolution has
seminorm $O(\mu^{3/2})$, so the monotonicity constant is at least
$c_4\mu$. For \eqref{evgap} the loss per eigenvalue is at most
$C\mu^{-1}N^{-2b}\le CN^{-b}$. In \eqref{smallevgap} the comparison
is for the bare diagonals, and at least one spatial mode is nonzero.
The monotonicity constant is then uniform. For the omitted pure zero
pairs, if $\ell+h\ne0$ the modulus is at least
$c_0'\gamma N^{-\tau}-2m_0\mu\ge c_5 N^{-b}$ by \eqref{time-dc}.
If $\ell+h=0$ it equals $2m_0\mu$. The latter entries are constant in
the parameter. Finally $\sum_m N_m^{2n-b}\le C L^{2n-b}$, which
proves the assertion.
\end{proof}

At each step the retained set is compact. Indeed, the inequalities
are closed relative to the preceding compact set, by continuity of
the coefficients and finite-dimensional spectra. No extension of
the frequency maps across the deleted sets is needed.

\section{A conditional Green function estimate}\label{sec:green}

Fix a step $m$ and a retained parameter. Throughout the proof we use
the matrix $K$ in \eqref{K} at this step, even on the smallest boxes.
We first specify the constants used here and in
Section~\ref{sec:parameters}. Set
\begin{equation}\label{gr:choice}
 \begin{aligned}
 C_n&=100(T+n+10)^2, & 0<a&<(10C_n)^{-1},\\
 b&>(\tau+10)/a+2n, & B_*&=2b+2,
 \end{aligned}
\end{equation}
with $b$ an integer. All lower bounds on $L$ below are imposed after
fixing these constants and $K_*$ in \eqref{sc}.

A rectangle $\Lambda$ is the intersection of an axis-parallel integer
rectangle in the top box of radius $N_m$ with the index set of $K$.
In particular, the spatial indices are restricted as in
Section~\ref{sec:linear}. We allow degenerate intervals. Write
$x=(j,h)$ and use $|x-y|_1$ for lattice distances. For $z\in\mathbb C$
let
\[
 W_{xx}=\sqrt{\av j},\qquad
 H_\Lambda=W_\Lambda(K_\Lambda-zI)W_\Lambda ,
\]
where subscripts denote compressions. For each integer $1\le R\le N_m$
put
\begin{equation}\label{gr:width}
 i(R)=\min\big\{m,\min\{k\ge0:L_k\ge R^2\}\big\},
 \qquad t_R=s_{i(R)},\qquad \eta_R=\sigma_{i(R)} .
\end{equation}

\begin{proposition}\label{prop:green}
Assume \eqref{dc}--\eqref{double} with lower bound constant $\gamma$
and the bounds \eqref{ind}, allowing $e^{-0.6L_k}$ for the
increment at step $k$. There exists $C_*$ independent of $m,R,z$
and the center of $\Lambda$ with the following property.
If the coordinate intervals of $\Lambda$ have lengths at most $2R$
and $\|H_\Lambda^{-1}\|_{2\to2}\le R^{B_*}$, then
\begin{equation}\label{green}
 |(H_\Lambda^{-1})_{xy}|
 \le \exp\big(C_*\sqrt R-(t_R-\eta_R)|x-y|_1\big),
 \qquad x,y\in\Lambda .
\end{equation}
\end{proposition}

Only the rectangle in the premise needs an a priori inverse bound.
In particular, the induction below makes no additional parameter
exclusions for translated subrectangles or complex $z$.

\subsection{Widths on nested rectangles}
Decompose $H_\Lambda=D_\Lambda+Q_\Lambda$ with
\[
 \begin{aligned}
 (D_\Lambda)_{xx}&=\av j(\lam\cdot h+d_j-z),\\
 (Q_\Lambda)_{xy}&=\sqrt{\av j\av i}\,(b_m)_{ji}(h-h')
 \qquad (y=(i,h')) .
 \end{aligned}
\]
The diagonal of the convolution is included in $Q_\Lambda$. For
some absolute $c_0>0$ we have
\begin{equation}\label{gr:convolution}
 [Q_\Lambda]_{t_R}\le C e^{-c_0 L}.
\end{equation}
Indeed, write $i=i(R)$ and telescope $b_m$ starting at $b_i$.
The first term is bounded by $|b_i|_{s_i,-}$, and the two half-weights
in this norm account for $W$ on both sides, independently of the
spatial center. If $i<m$, the diameter in the lattice distance is
at most $2nR$. Since $t_R\le1$, all increments together cost at most
\[
 \sum_{k=i}^{m-1}e^{2nR}|b_{k+1}-b_k|_{s_{k+1},-}
 \le\sum_{k=i}^{m-1}e^{2nR-0.6L_k}
 \le C e^{-0.4L_i}.
\]
Here $L_i\ge R^2$ and $L_i\ge L$. The nested parameter sets make
all these comparisons at a common point possible. This argument
only uses the history of the convolution coefficients.

For $1\le R\le L^{10/a}$ the premise of
Proposition~\ref{prop:green} and \eqref{gr:convolution} imply
\[
 \|D_\Lambda u\|_2\ge (R^{-B_*}-Ce^{-c_0 L})\|u\|_2
 \ge \tfrac12 R^{-B_*}\|u\|_2 .
\]
Thus $[D_\Lambda^{-1}]_{t_R}\le 2R^{B_*}$. A Neumann series
in the weighted row and column norm gives
$[H_\Lambda^{-1}]_{t_R}\le4R^{B_*}$. Fix $C_*$ sufficiently large
that $4R^{B_*}\le e^{C_*\sqrt R}$ for all $R\ge1$.

For the rest of the proof suppose $R>L^{10/a}$ and put
$M=\lfloor R^a\rfloor$. Then $M\ge L^9$ and
\begin{equation}\label{gr:attachment}
 i(M)<i(R),\qquad t_M-\eta_M\ge t_R,\qquad
 \eta_R^{-1}\le C(1+\log R)^2 .
\end{equation}
In fact, if $i(R)<m$, then $i(R)>0$ and
$L_{i(R)-1}\ge 2R^2/3>M^2$. If $i(R)=m$, the case $m=0$ has
already been covered. For $m\ge1$, \eqref{sc} yields
\[
 \frac{N_m^{2a}}{L_{m-1}}
 \le C(m+1)^{4a} L_m^{2a-1}=o(1)
\]
uniformly in $m$ as $L\to\infty$. These observations prove the
first inequality. The second follows from the strip decrements,
and the last from $i(R)\le C(1+\log R)$.

\subsection{Two ways of localizing bad centers}
Let
\[
 \Lambda_x=\{y\in\Lambda:|y-x|_\infty\le M\}.
\]
A center $x$ is bad if $\|H_{\Lambda_x}^{-1}\|_{2\to2}>M^{B_*}$,
with the value $+\infty$ assigned at singularity. All other centers
are good. Call $(j,h)$ singular if
\begin{equation}\label{bare}
 |\lam\cdot h+d_j-E|\le 2/\av j,\qquad E=\Re z .
\end{equation}
Every bad center has a singular site in $\Lambda_x$. Otherwise the
diagonal inverse on this rectangle has norm at most $1/2$, and
\eqref{gr:convolution} gives an inverse of norm at most one.

We first count bad centers with bounded spatial index. Merely
counting solutions of \eqref{bare} could produce a large factor
from the time lattice when $r>1$.

\begin{lemma}\label{gr:low}
For every $H\ge1$ the number of bad centers $(j,h)$ with $|j|\le H$
is at most $C(1+H)^2 M^{3n}$.
\end{lemma}
\begin{proof}
Fix $j$ and the shape of the clipped rectangle relative to $(j,h)$.
There are at most $(2M+1)^{2n}$ choices of endpoints. The spatial
restriction is now fixed as well. Translation by $-h$ in time
identifies the unweighted matrix $K_{\Lambda_x}$ with
$K^0+(\lam\cdot h)I$ for a single Hermitian matrix $K^0$
of size at most $(2M+1)^n$. This follows from the convolution in
\eqref{K}. For invertible compressions,
\[
 H_{\Lambda_x}^{-1}
 =W_{\Lambda_x}^{-1}(K_{\Lambda_x}-zI)^{-1}W_{\Lambda_x}^{-1},
 \qquad \|W_{\Lambda_x}^{-1}\|_{2\to2}\le1 .
\]
Hence for each bad center, including singular compressions, some
eigenvalue $\beta$ of $K^0$ satisfies
$|\beta+\lam\cdot h-z|<M^{-B_*}$. If two distinct centers used
the same eigenvalue, then \eqref{dc} applied to the lift of
$h-h'$ with zero spatial momentum would give
\[
 c\gamma R^{-\tau}\le |\lam\cdot(h-h')|<2M^{-B_*}.
\]
This is impossible by \eqref{gr:choice}, since $M\ge R^a/2$,
$|h-h'|\le 2\sqrt n R$ and $\gamma^{-1}=L\le R^{a/10}$.
For $r=0$ there is only the empty time index. Summing over spectral
indices, shapes and spatial centers proves the claim.
\end{proof}

To treat high spatial indices use the projection
\[
 Y(x)=(j,\w'\cdot j-\lam\cdot h+E),\qquad
 Y(x+p)=Y(x)+U_p,\qquad Q(Y)=Y^\tr JY .
\]
At a singular site with $\Omega_j=|j|$ we have
\begin{equation}\label{gr:cone}
 |Q(Y(x))|\le \frac{2}{\av j}\left(2|j|+\frac{2}{\av j}\right)
 \le 8.
\end{equation}
The factor $\av j$ in $H_\Lambda$ is responsible for the uniform
bound in \eqref{gr:cone}.

\begin{lemma}\label{gr:high}
Choose sufficiently large fixed constants $C_0,C_1$, in that order,
and set
\begin{equation}\label{gr:geoscale}
 \begin{aligned}
 l_0&=M^2, &D_0&=C_0\gamma^{-2}l_0^{T+1},\\
 D&=M^2D_0, &J_0&=C_1\gamma^{-3}D^{7+3T/2}+10D .
 \end{aligned}
\end{equation}
The singular sites with $|j|>J_0$ split into clusters of diameter
at most $2D_0$ and isolated sites. The distance between distinct
clusters is greater than $D$. Each isolated site is at distance
greater than $l_0$ from every other site of this high singular set.
\end{lemma}
\begin{proof}
All high sites have ordinary spatial frequencies, since the exceptional
spatial indices form a fixed finite set. Fix a high singular $x$.
Suppose $x+p,x+q$ are high singular sites with independent integer
displacements of lengths at most $2D$. A nonzero pure time
displacement $p$ is impossible. Subtracting the two inequalities
\eqref{bare} gives $|\lam\cdot p_t|\le4/\av j$, in conflict with
$c\gamma D^{-\tau}\le|\lam\cdot p_t|$ by \eqref{gr:geoscale}.
When $r=0$ there are no such displacements.

Write $Y=Y(x)$, $u=U_p$, $v_1=U_q$, and $\nu=u\times v_1$.
By \eqref{gr:cone} and $|u|+|v_1|\le CD$,
\[
 |(JY)\cdot u|+|(JY)\cdot v_1|\le CD^2 .
\]
By \eqref{double}, with $\widehat\nu=\nu/|\nu|$,
\[
 |\nu|\ge c\gamma D^{-T/2},\qquad
 |Q(\widehat\nu)|\ge c\gamma^2D^{-T-4}.
\]
Decompose $JY=t\widehat\nu+w$, $w\in\operatorname{span}\{u,v_1\}$.
The smaller nonzero singular value of the matrix with rows
$u^\tr,v_1^\tr$ is at least $|\nu|/(CD)$, since the product of
the two singular values is $|\nu|$. Consequently
\[
 |w|\le C\gamma^{-1}D^{3+T/2},\qquad
 |t|^2|Q(\widehat\nu)|\le 8+2|t|\,|w|+|w|^2 ,
\]
where we used $Q(JY)=Q(Y)$. Since $|Q(\widehat\nu)|\le1$,
these inequalities imply
\[
 |j|\le |Y|\le C(1+|w|)/|Q(\widehat\nu)|
 \le C\gamma^{-3}D^{7+3T/2}.
\]
This contradicts the choice of $C_1$. Thus all high singular
neighbors within $2D$ of $x$ lie on one line through $x$ in the
\emph{original} lattice.

Now suppose that a line contains two high singular sites at distance
at most $l_0$. Its lattice points have the form $x_0+kp$ with
$p$ primitive, $|p|_1\le l_0$ and $k\in\ZZ$. The polynomial
$g(k)=Q(Y(x_0)+kU_p)$ has quadratic coefficient of absolute value
at least $c\gamma^2l_0^{-T}$ by \eqref{single}. For any three
high singular indices $k_1<k_2<k_3$ on this line, the second
divided difference equals that coefficient and is bounded by
\[
 \frac{1}{k_3-k_1}
 \left(\frac{16}{k_3-k_2}+\frac{16}{k_2-k_1}\right)
 \le \frac{32}{k_3-k_1}.
\]
Using the two extreme indices and any intermediate one shows that
the diameter along the line is at most $D_0$. With only two sites
this follows from the short edge itself.

Mark both endpoints of each edge of length at most $l_0$ between
high singular sites. Join marked sites at distance at most $D$.
Every connected component lies on a line, since any two consecutive
edges of a simple path are collinear by the first part of the
proof. Each component contains a short edge and hence has diameter
at most $D_0$. Different components are separated by more than $D$,
and the unmarked sites have the claimed isolation.
\end{proof}

\subsection{A weight constant near bad centers}
Call a bad center low if $|j|\le J_0+nM$, and denote their number
by $N_{\rm low}$. Any remaining bad center is within $nM$ of a
high singular site. Lemma~\ref{gr:low} and \eqref{gr:geoscale} give
\begin{equation}\label{gr:loss}
 D+J_0+M N_{\rm low}\le M^{C_n}\le R^{1/10}.
\end{equation}
Indeed $\gamma^{-1}\le M$ gives $D\le M^{2T+7}$ and
$J_0\le M^{5+(2T+7)(7+3T/2)}$ for large $L$. The power in
\eqref{gr:choice} absorbs the square of this bound and $M^{3n+1}$.

\begin{lemma}\label{gr:weight}
For each $y\in\Lambda$ there exists a nonnegative $1$-Lipschitz
function $f$ on $\Lambda$ such that $f(y)=0$ and
\[
 f(x)\ge (1-C/M)|x-y|_1-CR^{1/10}.
\]
For each bad center $x_0$, $f$ is constant on
$\{x\in\Lambda:|x-x_0|_1\le M\}$.
\end{lemma}
\begin{proof}
Thicken each high cluster and each isolated site by its $3nM$
neighborhood in the lattice distance, intersected with $\Lambda$.
The cluster neighborhoods have diameters at most $3D_0$ and mutual
distances at least $D/2$. Each isolated-site neighborhood has
diameter at most $6nM$ and distance at least $l_0/2$ from any
other neighborhood.

On the complete graph on $\Lambda$ assign cost zero to jumps within
one neighborhood, and cost $|x-x'|_1$ to all other edges. Write
$\rho_0(x,y)$ for the minimum cost. A minimizing path can visit each
neighborhood at most once after erasing returns and using a single
free jump per visit. Put $d=\rho_0(x,y)$. There are at most
$1+2d/l_0$ visits to isolated-site neighborhoods, since travel
from one such neighborhood to the next visited neighborhood costs
at least $l_0/2$. Their total free length is bounded by
$S=6nM(1+2d/l_0)$. Between consecutive visits to cluster
neighborhoods the sum of paid lengths and isolated-site jumps is
at least $D/2$. Thus the number of cluster visits is at most
$1+2(d+S)/D$. By the triangle inequality,
\[
 |x-y|_1\le d+S+3D_0(1+2(d+S)/D)
 \le (1+C/M)d+C(D_0+M).
\]

The function $f_0(x)=\rho_0(x,y)$ is $1$-Lipschitz and constant
on each neighborhood. For every bad center outside the low set its
entire radius-$M$ ball in the lattice distance lies in one of these
neighborhoods. For the remaining centers set
\[
 I=\bigcup_{x_0\ {\rm low}}[f_0(x_0)-M,f_0(x_0)+M],\qquad
 f(x)=\int_0^{f_0(x)}\mathbf1_{\RR\setminus I}(t)\,\dd t .
\]
This preserves all previous constancies, adds the required ones by
the Lipschitz bound, and decreases $f_0$ by at most $2MN_{\rm low}$.
The result follows from \eqref{gr:loss}.
\end{proof}

\subsection{Completion of the induction}
\begin{proof}[Proof of Proposition~\ref{prop:green}]
Use strong induction on $R$ at fixed $m$. The base range was
proved above. Assume the assertion at scale $M$ and fix $y$.
Take $f$ from Lemma~\ref{gr:weight} and write
\[
 \eta=\eta_R,\qquad \beta=t_R-\eta/2,\qquad
 V_{xx}=e^{\beta f(x)},\qquad g=VH_\Lambda V^{-1}u .
\]
For a good center $x$, put $S=\Lambda_x$ and $G=H_S^{-1}$. The
induction hypothesis and \eqref{gr:attachment} give
$|G_{xw}|\le e^{C_*\sqrt M-t_R|x-w|_1}$ for $w\in S$. The equation
on $S$, solved for the row $x$, reads
\[
 u_x=\sum_{w\in S}e^{\beta(f(x)-f(w))}G_{xw}g_w
 -\sum_{\substack{w\in S\\v\in\Lambda\setminus S}}
 e^{\beta(f(x)-f(v))}G_{xw}(Q_\Lambda)_{wv}u_v .
\]
In the second sum $|x-w|_1+|w-v|_1\ge M$, even at a clipped
boundary. Using \eqref{gr:convolution} and the Lipschitz bound
leaves a factor $e^{-\eta M/2}$ there. Hence
\begin{equation}\label{gr:good}
 |u_x|\le A_M(\|g\|_\infty+e^{-\eta M/2}\|u\|_\infty),\qquad
 A_M=C(1+R)^n e^{C_*\sqrt M}.
\end{equation}

Set $P_V=VH_\Lambda V^{-1}-H_\Lambda$. The diagonal part cancels,
so $[P_V]_0\le 2[Q_\Lambda]_{t_R}$. In a bad column $x$ the entry
$(P_V)_{wx}$ vanishes for $|w-x|_1\le M$, by the constancy of $f$.
Consequently, uniformly in the row $w$,
\[
 \sum_{x\ {\rm bad}} |(P_V)_{wx}|
 \le 2e^{-\eta M/2}[Q_\Lambda]_{t_R}.
\]
For the good columns use \eqref{gr:good} to bound the corresponding
components of $u$. Applying the unweighted inverse to
$H_\Lambda u=g-P_Vu$ gives
\[
 \|u\|_\infty\le C R^{B_*+n} A_M
 \big(\|g\|_\infty+e^{-\eta M/2}\|u\|_\infty\big),
\]
where $\#\Lambda\le(2R+1)^n$ accounts for the norm conversion.
By \eqref{gr:attachment},
$\eta M/2$ dominates $C_*\sqrt M+(B_*+2n)\log(1+R)$ uniformly
in the induction range for large $L$. Absorb the last term.

Finally take $g=e_y$. Since $f(y)=0$,
$u_x=e^{\beta f(x)}(H_\Lambda^{-1})_{xy}$. The weight lemma and
$C/M\ll\eta$ give $\beta f(x)\ge(t_R-\eta)|x-y|_1-CR^{1/10}$.
The remaining loss satisfies
\[
 \log(2CR^{B_*+n} A_M)+CR^{1/10}\le C_*\sqrt R
\]
after increasing the initial threshold for $L$, with the same $C_*$
as in the base range. This proves \eqref{green}.
\end{proof}

\section{Inverting the homological equations}\label{sec:inverse}

Fix a step $m$, set $N=N_m$, $\sigma=\sigma_m$, and work on the
set retained in Section~\ref{sec:parameters}. We use the hypotheses of
Proposition~\ref{prop:green}, including the bounds on the history of the
mixed block. The estimates below have two features. The pair equation
has a single time index even though the spectral estimate involves two
independent time indices. Moreover, the norm of a pair coefficient
measures decay in $i+j$, which can vanish at arbitrarily large $i,j$.
We account for each feature in constructing the approximate inverse.

Throughout this section $E_m$ denotes a bound of the form
\begin{equation}\label{eq:inverse-cost}
 E_m=C(1+N+\sigma^{-1})^{C} \exp(C\sqrt N),
\end{equation}
where $C$ can depend on the fixed exponents, in particular on $b$.
The constant may be increased a fixed number of times. Put
\[
 \chi=\begin{cases}
  1 &\text{in the odd sector},\\
  \mu^{-1}&\text{in the even sector}.
 \end{cases}
\]
Choose $\kappa>0$ with $16\kappa(1+\sup(|\w'|+|\lam|))<1$,
using a fixed bounded neighborhood of the initial frequency box.
All assertions include $r=0$, when every time index ranges over the
singleton $\ZZ^0$.

\begin{proposition}[Approximate right inverses]\label{prop:solve}
Let $4\sigma<s\le s_m$ and $s_-=s-4\sigma$. For a symmetric
pair source $G$ of finite $|\cdot|_{s,+}^{\rm L}$ norm and, in the
odd sector, a one-index source $f$ of finite $|\cdot|_{s,1}^{\rm L}$
norm, there exist linear choices $G\mapsto X$ and, respectively,
$f\mapsto u$ satisfying
\begin{equation}\label{solve}
 \begin{split}
 |X|_{s_-,+}^{\rm L}
 +e^{\kappa\sigma N}|\LL X-G|_{s_-,+}^{\rm L}
 &\le \chi E_m |G|_{s,+}^{\rm L},\\
 |u|_{s_-,1}^{\rm L}
 +e^{\kappa\sigma N}|\LL_1 u-f|_{s_-,1}^{\rm L}
 &\le E_m |f|_{s,1}^{\rm L}.
 \end{split}
\end{equation}
The first assertion holds in both sectors with $X=X^\tr$. The second is
for the odd sector. Both constructions respect the momentum
constraint. The operators in the residuals act on the full index sets.
\end{proposition}

\subsection{Resolvents on the two finite boxes}
The norm $[\cdot]^{(2)}_s$ on the product uses the sum of the two
lattice distances. By the triangle inequality the weighted row and
column norms are submultiplicative. The product norm of a tensor
product is bounded by the product of the factor norms.

\begin{lemma}\label{lem:double-inverse}
With the spectral exclusions of Section~\ref{sec:parameters},
\begin{equation}\label{inv}
 \begin{aligned}
 {}[K_N^{-1}]_{s_m-2\sigma}^{\rm L}&\le E_m
 &&\text{in the odd sector},\\
 {}[T_N^{-1}]_{s_m-2\sigma}^{(2),{\rm L}}&\le\chi E_m
 &&\text{in both sectors}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For $\dist(z,\spec K_N)\ge N^{-2b}/4$, self-adjointness gives
$\|(K_N-z)^{-1}\|_{2\to2}\le 4N^{2b}$. With the diagonal weight
$W$ of Section~\ref{sec:green}, the inverse of $W(K_N-z)W$
is $W^{-1}(K_N-z)^{-1}W^{-1}$ and has norm at most $N^{2b+2}$.
At $R=N_m$ the strip and loss in \eqref{green} are $s_m,\sigma_m$,
since $N_m^2\ge L_m$. Restoring the two factors $W$ costs at most
$CN$. Summing the remaining exponential
$e^{-\sigma|x-y|_1}$ costs at most $C\sigma^{-n}$. Thus
\begin{equation}\label{eq:single-z}
 [(K_N-z)^{-1}]_{s_m-2\sigma}\le E_m.
\end{equation}
At $z=0$ this applies by \eqref{gap} in the odd sector. For two
retained parameters $\rho,\widetilde\rho$, write $\Delta A$ for
the difference of the two values of $A$. By \eqref{K} and the bounds
for $b_m$,
\[
 [\Delta K_N]_{s_m}
 +[\Delta T_N]^{(2)}_{s_m}
 \le CN|\rho-\widetilde\rho|.
\]
Indeed, the diagonal is affine in the frequencies with coefficients
of size $O(N)$ and the convolution has bounded Lipschitz norm.
The identity
$\Delta(A^{-1})=-A(\rho)^{-1}(\Delta A)A(\widetilde\rho)^{-1}$
proves the first estimate in \eqref{inv}.

In the odd sector and also in the even sector when $\mu\ge N^{-b}$,
the product gap yields
\[
 \dist(\spec K_N,-\spec K_N)
 =\dist(0,\spec T_N)\ge \alpha,\qquad \alpha=N^{-2b}.
\]
Take the positively oriented boundary $\Gamma$ of the union of disks
of common radius $r_\Gamma\in(\alpha/4,\alpha/3)$ centered at the distinct
eigenvalues of $K_N$. Choose $r_\Gamma$ away from tangencies. The length is
at most $CN^n\alpha$. On $\Gamma$ the distance to either spectrum
is at least $\alpha/4$. The spectral theorem gives
\begin{equation}\label{cont}
 T_N^{-1}=\frac{1}{2\pi\ii}\int_\Gamma
 (z-K_N)^{-1}\otimes(z+K_N)^{-1}\,\dd z .
\end{equation}
Indeed, on a tensor product of eigenvectors with eigenvalues $u,v$,
the integral picks the residue of $(z-u)^{-1}(z+v)^{-1}$ at $u$,
which is $(u+v)^{-1}$. Applying \eqref{eq:single-z} at $z$ and $-z$
proves the product bound without a difference quotient. The inverse
identity applied directly to $T_N$ gives the Lipschitz estimate, with
no comparison of parameter-dependent contours.

It remains to treat the even sector with $\mu<N^{-b}$. Write
$T_N=D_2+V_2$ with
\[
 D_2(i,\ell,j,h)=\lam\cdot(\ell+h)+d_i+d_j,\qquad
 [V_2]_{s_m}^{(2),{\rm L}}\le C\mu^{3/2}.
\]
All diagonal entries with $(i,j)\ne(0,0)$ have modulus at least
$N^{-b}$ by the spectral exclusions. For $i=j=0$ and $\ell+h\ne0$,
\eqref{dc} gives a lower bound $c\gamma N^{-\tau}-2m_0\mu
\ge cN^{-b}$, since $N\ge L$ and $b>\tau+1$. For $i=j=0$,
$\ell+h=0$ the entry is $2m_0\mu$, independent of the external
parameter. Consequently, writing $\delta$ for a two-point difference
quotient and suppressing the subscript $s_m$ and superscript $(2)$,
\[
 [D_2^{-1}]\le C\mu^{-1},\qquad
 [\delta D_2^{-1}]\le CN^{2b+1}.
\]
In particular, for $Q=D_2^{-1}V_2$ we have
\[
 [Q]\le C\mu^{1/2}<1/2,\qquad
 [\delta Q]\le C(\mu^{1/2}+\mu^{3/2}N^{2b+1}).
\]
Since $[(I+Q)^{-1}]\le2$ and
$[\delta(I+Q)^{-1}]\le4[\delta Q]$, the identity
$T_N^{-1}=(I+Q)^{-1}D_2^{-1}$ gives \eqref{inv}.
The constancy of the exceptional diagonal entries is what keeps
the loss in the parameter estimate to one power of $\mu^{-1}$.
\end{proof}

\subsection{Lifting and projection}
We identify vectors on the product lattice with arrays $Y$ with
two indices $(i,\ell)$ and $(j,h)$. Define
\begin{align*}
 (J_1G)_{(i,\ell),(j,h)}
   &=\tfrac12\big(\mathbf 1_{\ell=0}+\mathbf 1_{h=0}\big)G_{ij}(\ell+h),\\
 (\PP Y)_{ij}(k)&=\sum_{\ell+h=k}Y_{(i,\ell),(j,h)} .
\end{align*}
The lift of a symmetric source is symmetric. We have $\PP J_1=I$
and for finitely supported $Y$,
\begin{equation}\label{eq:intertwining}
 \PP(KY+YK^\tr)=\LL(\PP Y).
\end{equation}
In fact the diagonal elements in the sum add to
$\lam\cdot k+d_i+d_j$. For the first convolution set
$a=\ell-\ell'$ and sum over $\ell'+h=k-a$ to get
$\sum_{l,a}b_{il}(a)(\PP Y)_{lj}(k-a)$. For the second, setting
$a=h-h'$ gives $\sum_{l,a}(\PP Y)_{il}(k-a)b_{jl}(a)$.
This gives \eqref{L}, including the transpose on the right.
Compression of $Y\mapsto KY+YK^\tr$ to the complete product box
$\Pi_N^{(2)}=\Pi_N\otimes\Pi_N$ is exactly $T_N$.

\begin{proof}[Proof of Proposition~\ref{prop:solve}]
For pair indices put
\[
 R_{ij}=\max(|i|_\infty,|j|_\infty),\qquad q=|i+j|_1+|k|_1 .
\]
Split the data into $G=G_U+G_V+G_{\rm rem}$ where
\begin{align*}
 G_U&=\mathbf 1_{\{R_{ij}\le N/2,\ |k|_\infty\le N/2\}}G,\\
 G_V&=\mathbf 1_{\{R_{ij}>N/2,\ q\le\kappa N\}}G .
\end{align*}
The remainder has $q>\kappa N$, so that
$|G_{\rm rem}|_{s_-,+}^{\rm L}\le e^{-4\kappa\sigma N}|G|_{s,+}^{\rm L}$.

\smallskip
\noindent\emph{The inner part.}
Extend $Y=T_N^{-1}J_1G_U$ by zero outside the product box
and put $X_U=\PP Y$. Equation \eqref{eq:intertwining} yields
\begin{equation}\label{eq:inner-leak}
 \LL X_U-G_U=\PP(I-\Pi_N^{(2)})(KY+YK^\tr).
\end{equation}
For $x=(i,\ell,j,h)$ set
\begin{align*}
 w(x)&=\sqrt{\av i\av j}
  \exp\big(s_-(|i+j|_1+|\ell|_1+|h|_1)\big),\\
 w_U(x)&=w(x)\exp\big(\sigma(|x|_\infty-N/2)_+\big).
\end{align*}
The projection has norm at most one from $\ell^1(w)$ to the
$|\cdot|_{s_-,+}$ space. This follows by bounding each supremum
by the sum over the corresponding pairs and using
$|\ell+h|_1\le|\ell|_1+|h|_1$. On the support of the lifted data
the extra exponential equals one and $|\ell|_1+|h|_1=|\ell+h|_1$.
For fixed $i+j$ there are at most $CN^2$ choices of $i$.
Thus
\[
 \|J_1G_U\|_{\ell^1(w_U)}\le CN^2 |G|_{s,+}.
\]
For $x,y$ in the product box,
$w_U(x)/w_U(y)\le CN\exp((s-3\sigma)|x-y|_1)$.
The column sum bound in \eqref{inv} now gives
\[
 \|Y\|_{\ell^1(w_U)}^{\rm L}
 \le CN^3\chi E_m |G|_{s,+}^{\rm L}.
\]
Here and below all data restrictions and weights are parameter
independent, so the estimates apply to differences by the product rule.

Only the convolution contributes on the right of
\eqref{eq:inner-leak}. When the first index changes from $(l,\ell')$
to $(i,\ell)$, the ratio of output to input weights is bounded by
\[
 \sqrt{\av i/\av l}\,
 \exp\big((s-3\sigma)(|i-l|_1+|\ell-\ell'|_1)\big).
\]
Multiplying by $|b_{il}(\ell-\ell')|$ and summing over the output
gives at most $|b_m|_{s_m,-}$, since the unused factor is
$\av l^{-1}\le1$. Interchanging the two indices gives the bound for
the second convolution. Off the product box $w/w_U\le e^{-\sigma N/2}$.
Projection and enlargement of the constant in \eqref{eq:inverse-cost}
therefore give
\[
 |X_U|_{s_-,+}^{\rm L}
 +e^{\sigma N/2}|\LL X_U-G_U|_{s_-,+}^{\rm L}
 \le \chi E_m |G|_{s,+}^{\rm L}.
\]
This estimate controls even those terms crossing the boundary in
one time index whose projected time index is small.

\smallskip
\noindent\emph{The unbounded part.}
Define
\[
 V=\{R_{ij}\ge N/4,\ q\le 2\kappa N\},\qquad
 \rho_V=\max(0,N/2-R_{ij},q-\kappa N).
\]
Both spatial indices in $V$ have maximum norm at least
$R_{ij}-2\kappa N\ge R_{ij}/2$. For large $N$ neither belongs to the
finite set of exceptional frequencies. The unperturbed diagonal of
\eqref{L} on $V$ satisfies
\[
 D(i,j,k)=|i|+|j|-\w'\cdot(i+j)+\lam\cdot k\ge R_{ij}/2 .
\]
Its difference quotient is bounded by $Cq\le CR_{ij}$. In particular
$|D^{-1}|+|\delta D^{-1}|\le C/R_{ij}$ there.

On the whole index set use the norm
\[
 \|Z\|_V=\sum_{p,k}e^{s_-(|p|_1+|k|_1)}
 \sup_{i+j=p}\sqrt{\av i\av j}\,e^{\sigma\rho_V(i,j,k)}
 |Z_{ij}(k)|.
\]
Write $\mathcal B_2$ for the sum of the two convolutions in
\eqref{L}. We claim
\[
 \|\mathcal B_2 Z\|_V^{\rm L}
 \le 2|b_m|_{s_m,-}^{\rm L}\|Z\|_V^{\rm L}.
\]
For the first convolution, fix $a=l-i$ and the time shift $h$.
The input coefficient of $Z$ is indexed by $(l,j,k-h)$, with
$l+j=p+a$. The change in $\rho_V$, as well as the change in $q$,
is at most $|a|_1+|h|_1$. The combined exponential cost is at most
$e^{(s-3\sigma)(|a|_1+|h|_1)}$ and the two half-weights at the
contracted index leave the factor $\av l^{-1}$. For each $i$ and $a$
the index $l$ is unique. Taking the supremum and summing over $p,k$
then $a,h$ proves the asserted bound for this convolution with
constant one. Exchange the roles of $i,j$ for the other convolution.

On the closed subspace supported in $V$, solve
\[
 X_V+D^{-1}\mathbf 1_V\mathcal B_2 X_V=D^{-1}G_V.
\]
The operator added to the identity has norm, including its Lipschitz seminorm, at most
$CN^{-1}|b_m|_{s_m,-}^{\rm L}<1/2$. The Neumann series converges
in the indicated space of families. Since $\rho_V=0$ on the support
of $G_V$,
\[
 \|X_V\|_V^{\rm L}\le CN^{-1}|G|_{s,+}^{\rm L}.
\]
The equation itself gives $DX_V=G_V-\mathbf 1_V\mathcal B_2X_V$
on $V$. In particular $(\Omega_i+\Omega_j)/D$ and its parameter
difference quotients are bounded there, so $\Omega X_V$ and $X_V\Omega$
have finite pair norm as well. This justifies the action of the
unbounded diagonal.
The only error of the zero extension is
$\mathbf 1_{V^c}\mathcal B_2 X_V$. On $V^c$ we have
$\rho_V\ge\kappa N$, whence
\[
 |\LL X_V-G_V|_{s_-,+}^{\rm L}
 \le CN^{-1}e^{-\kappa\sigma N}|G|_{s,+}^{\rm L}.
\]
Adding the estimates proves the first line of \eqref{solve} for
$X=X_U+X_V$. Both inversions commute with exchange of the two
indices. The two solution regions may overlap, because the residuals
add by linearity and the splitting was made on the sources.

\smallskip
\noindent\emph{The one-index equation.}
Use $u=K_N^{-1}\Pi_{\lfloor N/2\rfloor}f$ extended by zero and the weight
\[
 w_1(x)=\sqrt{\av j}\exp\big(s_-|x|_1+
      \sigma(|x|_\infty-N/2)_+\big),\qquad x=(j,\ell).
\]
The ratio inside the box is bounded by
$C\sqrt N e^{(s-3\sigma)|x-y|_1}$, so \eqref{inv} bounds
$\|u\|_{\ell^1(w_1)}^{\rm L}$ by $E_m|f|_{s,1}^{\rm L}$.
Outside the box the convolution obeys the same one-index weight
ratio as in \eqref{eq:inner-leak}, giving a loss at most
$e^{-\sigma N/2}E_m|f|_{s,1}^{\rm L}$ after removing the extra
weight. The discarded data cost at most $e^{-2\sigma N}|f|_{s,1}^{\rm L}$.
This proves the second line of \eqref{solve}. To return from the
reindexed coefficients to the original angles, restore the unique
first two Fourier components fixed by $Pk=-i-j$ for pairs and
$Pk=-j$ for single indices.
\end{proof}

\subsection{Cost of a step}
For a zero-mean scalar source, the inverse of $\partial_\w$ with
zero mean divides the $k$th Fourier coefficient by $\ii\w\cdot k$.
The absolute value of the multiplier and its difference quotient
are bounded together by $C\gamma^{-2}\av k^{2\tau+1}$ by \eqref{dc}.
After loss of $\sigma$ in the angular strip the cost is at most
$C\gamma^{-2}\sigma^{-2\tau-1}$ in the weighted Fourier sum.

Fix $K_*$ in \eqref{sc} so that $\kappa K_*\ge12$. We denote by
$G_m$ a common bound for the finitely many products of fixed powers
of $E_m$, $1+N_m$, $\sigma_m^{-1}$ and $\gamma^{-1}$ needed in
one step, including fixed constants. Powers of $\chi$ are always
displayed separately. Increasing the lower threshold for $L$ once
these powers have been fixed, we have
\begin{equation}\label{cost}
 G_m\le e^{0.01L_m},\qquad
 e^{-\kappa\sigma_m N_m}\le e^{-12L_m}.
\end{equation}
Indeed, $\sqrt{N_m}/L_m\le C(m+1)/\sqrt{L_m}$ tends to zero as
$L\to\infty$ uniformly in $m$, and the logarithms of all polynomial
factors divided by $L_m$ do likewise.

\section{The nonlinear iteration in the odd subspace}\label{sec:odd}

We now work with $\NN=\NO$. The small quantity to be squared at each
step is the norm of the low part in \eqref{split}. The high part stays
of order $\ve$. Its contribution to the equations for the low part
must therefore be included at first order in the generating function.

\subsection{Flows used in the iteration}
Write $\|\cdot\|_m=\|\cdot\|_{s_m,R_m}^{\bL}$. For an intermediate
loss $h$ write $\|\cdot\|_{m,h}=\|\cdot\|_{s_m-h,R_m-h}^{\bL}$.
All parameter norms in a step are taken after restricting to the
retained set as necessary.

\begin{lemma}\label{lem:flow}
Let $F=F_0+F_1+F_y+F_2$ have the four types of $R_{\rm low}$,
be real on the real subspace and satisfy \eqref{mom}. Put
$\delta=\|F\|_{s,R}^{\bL}$. For fixed $p=1/2$ or $3$ there are
constants $C_p,d_p$ such that, if $C_p h^{-d_p}\delta$ is sufficiently
small compared to $h$, the time-one map $\Phi_F$ and its inverse exist
on smaller neighborhoods, using an angular margin $h$. On fixed bounded
balls in the actions and in $h^p$, the displacement and its first two
differentials have supremum and parameter Lipschitz bounds
$C_p h^{-d_p}\delta$. The maps are symplectic and commute with spatial
translations.
\end{lemma}

\begin{proof}
In the complexified chart the angular vector field depends only on
$\theta$. The normal vector field is affine in $(z,\bar z)$, and the
action component is linear in $y$ with an additional polynomial of
normal degree at most two. For the normal translation, each Fourier
index fixes one spatial index. Its $p$-weight is absorbed on reducing
the width by $h/8$. The linear normal part satisfies
Lemma~\ref{lem:matrix}. The scalar quadratic forms in the action
component are bounded by the same matrix estimate at $p=0$ and the
embedding $h^p\hookrightarrow\ell^2$. Up to three derivatives of this
vector field on a strip reduced by $h/2$ are thus at most
$C_p h^{-d_p}\delta$, including differences. In these bounds, factors
of $R^{-1}$ are uniformly bounded.

Integrating the equation for $|t|\le1$ keeps its trajectories within
the initial domain if one leaves the stated margin and enlarges the
fixed balls slightly for evaluating the field. The integral equations
for the derivative $J$ and second derivative $D$ have right-hand sides
$DX_F J$ and $DX_F D+D^2X_F[J,J]$. Gronwall's inequality gives the
assertion for $J-I,D$. Subtracting the same integral equations at two
parameters uses the third derivative bound and gives the Lipschitz
assertion. Differentiation of the symplectic pairing of two transported
vectors gives zero by the symmetric second derivative of $F$. This
calculation involves the bounded generator $X_F$ on both spaces.
Translation equivariance follows from invariance of $F$. Negative
time gives the inverse.
\end{proof}

\subsection{A triangular system for the generator}
At a fixed step suppress $m$ and write
\[
 H=e+N+D+Q,\quad D=R_{\rm low},\quad Q=P_{\ge3},\quad
 e_m=\|D\|_m,\quad q_m=\|Q\|_m .
\]
Assume \eqref{ind} up to this step and
\begin{equation}\label{iter-hyp}
 e_m\le e^{-1.7L_m},\qquad q_m\le C_1\mu^2.
\end{equation}
Impose the conditions of Section~\ref{sec:parameters} for this step.
Let $\mathcal A_jF_j=\Pi_j\br N{F_j}$, with the index $j$ referring
to a type of monomial. Write $[\,\cdot\,]_\theta$ for angular averaging.
We solve, in the displayed order,
\begin{align}
 \mathcal A_0 F_0&=-\Pi_0 D,\label{tri1}\\
 \mathcal A_1 F_1&=-\Pi_1(D+\br Q{F_0})+\mathcal E_1,\label{tri2}\\
 V&=D+\br Q{F_0+F_1},\label{tri3}\\
 \mathcal A_y F_y&=-\Pi_y V+[\Pi_y V]_\theta,\label{tri4}\\
 \mathcal A_2 F_2&=-\Pi_2 V+\mathcal E_2.\label{tri5}
\end{align}
Here $\mathcal E_1,\mathcal E_2$ are the residuals supplied by
Proposition~\ref{prop:solve}. On scalar and $y$ terms the operator is
$-\partial_\w$ with the zero-mean convention for the inverse.
On normal terms use \eqref{hom}. For example, if the coefficient of
$\bar z^\tr$ in the source to be canceled is $f$, apply the single
inverse to $-\ii f$ since $(-\ii)(-\ii f)=-f$. Restore the conjugate
coefficients and the symmetric factor $1/2$. This gives a real
generator satisfying \eqref{mom}.

To verify this order, a bracket of homogeneous weights $d_1,d_2$
has weight $d_1+d_2-2$ whenever nonzero. The term $\br Q{F_0}$
can start at weight one, $\br Q{F_1}$ at weight two, and
$\br Q{F_y+F_2}$ at weight three. Moreover
\begin{equation}\label{mixcorrection}
 \br N{F_y}=-\partial_\w F_y+
       \sum_{a=1}^n \bar z^\tr(\partial_{\theta_a}B)z\,
                              \partial_{y_a}F_y .
\end{equation}
The last term is mixed. The other three brackets with $N$ have only
their indicated types. Thus, up to the residuals, the weight at most
two part of $D+\br NF+\br QF$ consists of $[\Pi_y V]_\theta$
and the mixed block
\begin{equation}\label{mixedchange}
 \Pi_{\rm mix}\br Q{F_0+F_1}
 +\sum_a\bar z^\tr(\partial_{\theta_a}B)z\,\partial_{y_a}F_y .
\end{equation}
In particular an estimate of the form $O(q_m e_m)$ in the uncanceled
low part would be insufficient at late stages. Equations
\eqref{tri2}--\eqref{tri5} remove these first-order terms.

\begin{proposition}[One nonlinear step]\label{prop:step}
Let $H_+=H\circ\Phi_F$ and use the decomposition \eqref{split} at the
next widths. Write $D_+,Q_+$ for the corresponding low and high parts.
With the convention on $G_m$ in \eqref{cost}, we have
\begin{align}
 \|F\|_{m,20\sm}+\|\br NF\|_{m,20\sm}
        &\le G_m e_m,\label{Fest}\\
 \|D_+\|_{m+1}&\le G_m(e_m^2+e^{-12L_m}e_m),\label{low-next}\\
 |e_+-e|^{\bL}+|\w_+-\w|^{\bL}
     +|b_+-b|_{s_{m+1},-}^{\bL}
        &\le G_m e_m,\label{omega-next}\\
 \|Q_+-Q\|_{m+1}&\le G_m(q_m e_m+e_m^2).\label{high-next}
\end{align}
The new mixed block is Hermitian on real angles.
\end{proposition}

\begin{proof}
Use $\sigma=\sigma_m$ as the unit of loss in both the angle and the
radius. A scalar inversion costs one unit by Section~\ref{sec:inverse}.
Use two more for $\br Q{F_0}$ and four for \eqref{tri2}. On this
domain the bound for $F_1$ is a fixed product of the costs of the
scalar inverse, \eqref{bracket} and \eqref{solve}, times $e_m(1+q_m)$.
Use two units to form \eqref{tri3} and at most four for
\eqref{tri4}--\eqref{tri5}. The two final inversions can be made
on the same strip. Formula \eqref{mixcorrection} takes at most two
more units. The factors due to changing between \eqref{coeff} and
\eqref{one}--\eqref{plus} are uniform. It follows that on the
domain reduced by $20\sigma$,
\[
 \|F\|+\|\br NF\|\le G_m e_m,\qquad
 \|\mathcal E_1\|+\|\mathcal E_2\|\le G_m e^{-12L_m}e_m .
\]
In particular \eqref{Fest} bounds the full bracket by
\eqref{tri1}--\eqref{tri5} and \eqref{mixcorrection}. The free
normal Hamiltonian itself has not been estimated in \eqref{coeff}.

For clarity, the identity used for the composition is
\begin{equation}\label{lie}
 \begin{split}
 H_+&=H+\br NF+\br QF+\mathcal R,\\
 \mathcal R&=\br DF+
 \sum_{k\ge2}\frac{1}{k!}
  \left(\ad_F^{k-1}\br NF+\ad_F^k(D+Q)\right).
 \end{split}
\end{equation}
To justify it first use the scalar identity
$N\circ\Phi_F^t=N+\int_0^t\br NF\circ\Phi_F^v\,\dd v$
on a small $h^3$ ball. Here the diagonal quadratic form is continuous,
and the derivative is given by the displayed bracket by density of
finite sequences and Lemma~\ref{lem:matrix}. In particular the sums
in that derivative are legitimate on $h^3$. The evaluated bracket
has the finite coefficient bound \eqref{Fest}. For it and $D+Q$
the convergent Lie expansions follow from \eqref{iterated}, or by
successive differentiation of the analytic flow for complex time on
a disk of radius greater than one. Termwise integration gives
\eqref{lie}. This avoids any assumption that the free wave vector
field is a bounded vector field on $h^3$.

Use the remaining margin $80\sigma$ in \eqref{iterated}.
The series starting with $\br NF$ costs at most
$C\sigma^{-2}\|F\|\,\|\br NF\|$ after its first term.
The series for $D+Q$ starting at order two costs at most
$C\sigma^{-4}\|F\|^2(e_m+q_m)$. Also $\|\br DF\|\le
C\sigma^{-2}e_m\|F\|$. In each estimate the input norms may be
taken at loss $20\sigma$. Thus $\|\mathcal R\|_{m+1}\le G_m e_m^2$.
Here and in the preceding estimates one first collects the fixed
products of polynomial and inverse costs, then uses \eqref{cost}
once with enlarged fixed constants.

Project the mean scalar, the mean $y$ term and the entire mixed part
onto the new $e,\w,B$. Retain the other low terms in $D_+$. The
cancellation verified above gives \eqref{low-next}. The means and
\eqref{mixedchange}, including the relevant projections of $\mathcal R$,
give \eqref{omega-next}. The high part changes only by the high
projection of $\br QF+\mathcal R$, proving \eqref{high-next}.
Reality and translation invariance are preserved by the flow, which
in particular proves Hermitian symmetry.
\end{proof}

\subsection{Iteration and limit}
At the initial step $e_0$ in \eqref{iter-hyp} denotes the low norm,
not the constant in \eqref{split}. Both $e_0$ and $q_0$ are at most
$C\mu^2$. Choose $C_1$ larger than twice the constant for $q_0$.
By \eqref{cost} and \eqref{low-next},
\[
 e_{m+1}\le e^{-3.39L_m}+e^{-13.69L_m}
                 \le e^{-1.7 L_{m+1}} .
\]
The frequency and block increments are at most $e^{-1.69L_m}$.
Including the initial mixed term, their sum is $O(\mu^{1.69})$,
which closes \eqref{ind}. Finally,
\begin{equation}\label{Qbound}
 \sum_{m\ge0}G_m(C_1\mu^2 e^{-1.7L_m}+e^{-3.4L_m})
        =O(\mu^{3.39})=o(\mu^2).
\end{equation}
Thus the bound on $q_m$ and also an estimate for the actual
difference between the first and last high parts follow by induction.
There is no requirement that $Q_m$ tend to zero.

Write $E_{\rm o}$ for the intersection of the nested compact parameter
sets. Lemmas~\ref{lem:arithmetic} and \ref{lem:gaps} give loss at most
$C\gamma$ in the initial $\rho$-box. On $E_{\rm o}$ the coefficients
converge in the limiting widths $s_\infty,R_\infty$ by absolute
summability, including the two-point estimates. In particular
\begin{align}
 |\w_*-\w_m|^{\bL}+|b_*-b_m|_{s_\infty,-}^{\bL}
       &\le C e^{-1.69L_m},\label{limit-tail}\\
 \|Q_*-Q_0\|_{s_\infty,R_\infty}^{\bL}&\le C\mu^{3.39}.\label{Qlimit}
\end{align}

Let $\Phi^{(m)}=\Phi_{F_0}^{1}\circ\cdots\circ\Phi_{F_{m-1}}^{1}$
where the subscripts here denote successive full generators.
On a common smaller domain, Lemma~\ref{lem:flow} bounds the displacements
of each map and inverse, and their first two derivative deviations,
by numbers $\delta_m=C\sigma_m^{-d}G_m e_m$. We have
$\sum_m\delta_m\le C\mu^{1.6}$, and may assume $\delta_m<\sigma_m$
for every $m$. Here $d$ is fixed for the two spaces under consideration.
One may choose two nested balls of fixed small radii in those spaces
and strips strictly inside $s_\infty$, with the total displacement
smaller than each margin. Thus both orders of composition are defined
from the inner to the outer domain. The first derivative of every
partial composition is bounded by $\prod_m(1+\delta_m)$, and the
second by $C\sum_m\delta_m$ by the chain rule. Telescoping successive
compositions gives uniform convergence. For the parameter difference
of a composite $A\circ B$, split the difference into the change of
$A$ at a fixed argument and its derivative times the change of $B$
in integral form. The derivative of the composite satisfies the
same recurrence with an additional term bounded by the second
derivative times the parameter difference of the argument. The
bounds just given yield uniform Lipschitz constants for the compositions
and first derivatives. Equivalently one may apply Cauchy estimates
to their two-point differences on a common slightly smaller domain.
Thus the limits are analytic with Lipschitz dependence, and
the limits of the inverse compositions are mutual local inverses by
passing to the identities on an inner domain. The symplectic identity
passes to the limit on both $h^3$ and $h^{1/2}$. The two limits agree
where both are defined.

Denote the limiting map by $\Phi_*$ and compose it with \eqref{chart}
and the real inverse Fourier chart to obtain $\Psi$. On a small
$h^3$ domain the scalar identity for the limit is
\begin{equation}\label{nf}
 H_{\rm ph}\circ\Psi=e_*+\w_*\cdot y+
      \bar z^\tr(\Omega+B_*(\theta))z+Q_*(\theta,y,z,\bar z),
 \qquad B_*^*=B_* ,
\end{equation}
with a possible change in the additive constant. Indeed
Lemma~\ref{lem:calc} permits passage to the limit for the bounded
terms, and the diagonal form is continuous there. The high part has
no monomial of weight below three.

\begin{proposition}\label{prop:embed}
On $E_{\rm o}$ the image of $(\theta,0,0)$ under $\Psi$ is the
invariant torus of part~{\rm(1)} of Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Let $e_{\rm rot}=(\w_*,0,0)$ and $R=D\Psi(\theta,0,0)$. For a smooth
test direction $w$, \eqref{nf} and symplecticity give
\[
 \mathfrak s_{\rm ph}(R e_{\rm rot},Rw)
   =-\dd(H_{\rm ph}\circ\Psi)[w]
   =\mathfrak s_{\rm ph}(X_{H_{\rm ph}}(\Psi),Rw).
\]
Here $\mathfrak s_{\rm ph}$ is the physical symplectic form. The point
$\Psi(\theta,0,0)$ has $h^3$ regularity in complex coordinates and
its wave vector field belongs to the energy space. Since $R$ is an
isomorphism on the energy coordinates, the images of test directions
are dense. Nondegeneracy proves the equality of the two vectors.
The first component $U$ of the embedding therefore has momentum
component $\partial_{\w_*}U$ and solves \eqref{wave}. The chart has
positive tangential actions on this neighborhood. Invertibility of
$\Phi_*$ and the chart, with angles taken modulo $2\pi$, proves the
embedding assertion.

On a fixed smaller angular strip the distance from the initial
embedding in $h^3$ coordinates is at most $C\mu^{1.6}$ including
parameter differences. Equivariance, preserved at every step, shows
that $\widehat U(k,j)=0$ unless $Pk+j=0$. Indeed translating the angles
by $P^\tr\beta$ translates the physical profile to $x-\beta$.
Contour shifting in the angular variables gives exponential decay
in $|k|_*$ for each spatial coefficient of $U-U_0$. Since
$|j|_1=|Pk|_1$ on its support, summing at a sufficiently small fixed
$h$ gives \eqref{approx}, using $\mu^{1.6}\le\ve^{3/4}$ and
\eqref{limit-tail}. Finally \eqref{dc} passes to the limit by
Lemma~\ref{lem:arithmetic}. This proves the proposition.
\end{proof}

\section{The even variational equation and the constant mode}\label{sec:even}

We now fix the limiting torus on $E_{\rm o}$, allowing the parameter
to range over this entire set. Since $M_\xi$ vanishes on $\NE$, the
even variational problem is
\begin{equation}\label{eveq}
 v_{tt}-\Delta v+V(\theta,x)v=0,\qquad
 V=3\ve U(\theta,x)^2,\qquad \dot\theta=\w_* .
\end{equation}
In particular the free constant mode is a particle with zero restoring
force. A transformation using its inverse bare frequency would be
undefined.

\subsection{The positive principal coefficient}
Use \eqref{evenfreq} in the complex change of variables of
Section~\ref{sec:ham}, now on $\NE$. Add
$\frac12m_0^2\mu^2|\widehat v_0|^2$ to the free energy and subtract it
from the potential energy. This leaves \eqref{eveq} unchanged. Denote
the new normal variable by $z$. Direct differentiation of
$\frac12\int Vv^2\,\dd x-\frac12m_0^2\mu^2|\widehat v_0|^2$ gives
\begin{equation}\label{evenblocks}
 \begin{split}
 \ii\dot z&=(\Omega+B_0(\theta))z+C_0(\theta)\bar z,\\
 (B_0)_{ij}&=\frac{\widehat V(i-j)-m_0^2\mu^2\mathbf1_{\{i=j=0\}}}
                         {2\sqrt{\Omega_i\Omega_j}},\\
 (C_0)_{ij}&=\frac{\widehat V(i+j)-m_0^2\mu^2\mathbf1_{\{i=j=0\}}}
                         {2\sqrt{\Omega_i\Omega_j}}.
 \end{split}
\end{equation}
Here the hat denotes a spatial Fourier coefficient. Hence $B_0^*=B_0$,
$C_0^\tr=C_0$, and equivariance gives precisely the two momentum
constraints in Section~\ref{sec:linear}.

By distinctness and the half-plane hypothesis, for every angle
\[
 3\int U_0(\theta,x)^2\,\dd x
 =\tfrac32\sum_a a_a^2=m_0^2 .
\]
In particular the $(0,0)$ numerator in either block is bounded in a
fixed angular Fourier norm, including parameter differences, by
$C\mu^2\|U-U_0\|_{\mathcal A_h}^{\bL}\le C\mu^{7/2}$.
Dividing by $2m_0\mu$ gives $O(\mu^{5/2})$. With exactly one zero
index the loss is $O(\mu^{-1/2})$ relative to $\mu^2$, and with no
zero index the two half-weights are uniformly absorbed. For a given
pair of displacement and time index, the angular index of $\widehat V$
is unique. Since $|k|_*\le C|k|_1$, summing its Fourier norm at a
sufficiently small fixed width $s_0$ yields
\begin{equation}\label{evinit}
 |b_0|_{s_0,-}^{\bL}+|C_0|_{s_0,+}^{\bL}\le C\mu^{3/2}.
\end{equation}
The cancellation in the zero-zero entry is needed because the even
inverse in \eqref{inv} can cost $\mu^{-1}$.

\subsection{An iteration of real symplectic maps}
Restart the scales with the smaller $s_0$ just chosen and with
$100\sum_m\sigma_m<s_0/2$. All the inequalities for the scales hold
after increasing the lower threshold for $L$. The map $\rho\mapsto\w_*$
satisfies \eqref{bilip} with a uniformly small error and the limiting
arithmetic bounds on $E_{\rm o}$. At step $m$ use just the even
spectral exclusions of Section~\ref{sec:parameters}.

\begin{proposition}\label{prop:even}
There is a compact $E\subset E_{\rm o}$ with
$|E_{\rm o}\setminus E|\le C\gamma$ such that the even equation is
conjugate by a real symplectic, analytic, quasiperiodic linear map to
\begin{equation}\label{evenfinal}
 \ii\dot z=(\Omega+B_{\rm e}(\theta))z,\qquad B_{\rm e}^*=B_{\rm e}.
\end{equation}
The map and its inverse are bounded on $h^{1/2}$ and $h^3$ uniformly
in the real angles and in $E$. The mixed block has finite minus norm
on a positive strip.
\end{proposition}

\begin{proof}
On columns $(z,\bar z)^\tr$ write, at the current step,
\[
 \DD=-\ii\partial_{\w_*}+
 \begin{pmatrix} A&0\\0&-\bar A\end{pmatrix},\qquad
 \mathcal V=\begin{pmatrix}0&C_m\\-\bar C_m&0\end{pmatrix},
 \qquad A=\Omega+B_m .
\]
Conjugation of coefficients here means conjugation on real angles,
followed by analytic continuation. Solve \eqref{solve} with $G=-C_m$.
Write $X=X^\tr$ for the solution and put
\[
 F=\begin{pmatrix}0&X\\ \bar X&0\end{pmatrix},
 \qquad \mathcal R=\mathcal V+[\DD,F].
\]
The upper-right entry of $\mathcal R$ is
$C_m-\ii\partial_{\w_*}X+AX+X A^\tr$, since $\bar A=A^\tr$.
Its lower-left entry is minus the conjugate. The exponential $e^F$
preserves the real subspace and is symplectic. Indeed with
$J_1'=\diag(I,-I)$ one has $F^*J_1'+J_1'F=0$. On vectors of the form
$(z,\bar z)^\tr$ the pairing with $J_1'$ is a fixed imaginary multiple
of the real symplectic form.

Use the sum of the minus norms of the diagonal blocks and the plus
norms of the off-diagonal blocks for bounded perturbation matrices.
The lower blocks are measured by conjugating their coefficients on
real angles, which reflects the angular Fourier index.
By Lemma~\ref{lem:matrix} this norm is an algebra norm, with the
identity adjoined when necessary. If $c_m=|C_m|_{s_m,+}^{\bL}$ then,
at width $s_m-4\sigma_m$,
\[
 \|F\|^{\bL}\le C\mu^{-1}E_m c_m,\qquad
 \|\mathcal R\|^{\bL}\le C\mu^{-1}E_m e^{-12L_m}c_m .
\]
The factors $C$ include both blocks. On decreasing the width once
more, Lemma~\ref{lem:matrix} bounds $\Omega F,F\Omega$ on $h^p$
for any fixed $p\ge0$, and the angular derivative costs at most a
fixed power of $\sigma_m^{-1}$. Consequently the following identity
can first be used on smooth vectors, with the difference from $\DD$
extending as a bounded operator.
\begin{equation}\label{evenlie}
 \begin{split}
 e^{-F}(\DD+\mathcal V)e^F
  &=\DD+\mathcal R+
  \sum_{k\ge1}\frac{\operatorname{ad}_{F}^{k}\mathcal V}{k!}
   +\sum_{k\ge2}\frac{\operatorname{ad}_{F}^{k-1}
                           (\mathcal R-\mathcal V)}{k!}.
 \end{split}
\end{equation}
Here $\operatorname{ad}_{F}D=[D,F]$ for linear operators. For instance,
integrating $e^{-tF}[\DD,F]e^{tF}$ from $0$ to $1$ gives the terms
arising from the unbounded operator. The series after $\mathcal R$
are bounded by $C\|F\|^{\bL}(\|\mathcal V\|^{\bL}+\|\mathcal R\|^{\bL})$
when $\|F\|^{\bL}<1$. The transformed evolution still has Hamiltonian
block symmetries, by symplecticity of the change of variables (or by
taking commutators in the displayed block forms). In particular we
absorb its diagonal correction into a Hermitian $B_{m+1}$.

Since $\mu^{-1} e^{-12L_m}\le e^{-11 L_m}$, we obtain
\begin{equation}\label{evrec}
 |b_{m+1}-b_m|_{s_{m+1},-}^{\bL}+c_{m+1}
 \le \mu^{-1}G_m(c_m^2+e^{-12L_m}c_m).
\end{equation}
The induction $c_m\le\mu e^{-0.4L_m}$ starts by \eqref{evinit}.
The right side of \eqref{evrec} is at most
$\mu e^{-0.79L_m}+e^{-12.39L_m}\le\mu e^{-0.4 L_{m+1}}$.
The mixed increments sum to $O(\mu^{1.79})$ and satisfy the
history bound $e^{-0.6L_m}$ of Proposition~\ref{prop:green}.
In particular $|b_m|_{s_m,-}^{\bL}\le C\mu^{3/2}$ at every step.
The generating matrices are bounded by $e^{-0.39 L_m}$ after
the fixed factors have been absorbed in \eqref{cost}.

The ordered products of $e^{F_m}$ and the inverse products now
converge, since the sums of their deviations from the identity
converge in operator norm on both indicated spaces. On a narrower
fixed strip the same holds for their angular derivatives. The
products preserve the domain of $\Omega$ on $h^p$ since they converge
there also on $h^{p+1}$. Thus one can pass to the limit in the
evolution identity on this domain and then in the integral equation
on $h^p$. This gives \eqref{evenfinal}. The parameter loss is summable
by Lemma~\ref{lem:gaps}, which proves the proposition.
\end{proof}

\section{Variational flow and the tangential shear}\label{sec:stability}

Our next step separates a possible secular drift in the angles from the
normal motion. We use the single-index estimates once more, now at the
limiting torus. Throughout this section $s_\infty$ refers to the odd
iteration.

\subsection{The variational equation in the limiting chart}
Write $H'=H_{\rm ph}\circ\Psi$ on the odd space. At $(\theta,0,0)$ put
\[
 D(\theta)=H'_{yy},\qquad f(\theta)=H'_{\bar z y},\qquad
 A_*(\theta)=\Omega+B_*(\theta).
\]
Here $D$ is a real symmetric $n$ by $n$ matrix and $f$ has $n$
columns. By \eqref{nf}, \eqref{Qlimit} and the bound on $Q_0$,
\begin{equation}\label{fsize}
 \|D\|_{s_\infty}^{\bL}+|f|_{s_\infty,1}^{\bL}\le C\mu^2 .
\end{equation}
For angular matrices we sum the entrywise weighted Fourier norms,
and for columns of $f$ we sum \eqref{one}. The coefficient of $f$
comes from the term $\bar z^\tr f y+\mathrm{c.c.}$, so each column
has precisely the single-index momentum. In the tangent coordinates
$(a,\eta,\zeta)=(\delta\theta,\delta y,\delta z)$ the equations are
\begin{equation}\label{tri-var}
 \dot\eta=0,\qquad
 \ii\dot\zeta=A_*\zeta+f\eta,\qquad
 \dot a=D\eta+2\Re(f^*\zeta).
\end{equation}
All coefficients are evaluated at $\theta+\w_* t$. In particular the
mixed action-normal derivatives do contribute to the variational
dynamics.

Here are details justifying the use of \eqref{tri-var} for a weak
symplectic form. Let $R(t)=D\Psi(\theta+\w_*t,0,0)$, and let $L'(t)$
denote the right side of \eqref{tri-var} as a real operator. For test
directions $w,v$ with normal coordinates in $h^3$, differentiation of
the scalar Hamiltonian identity at the torus yields
\begin{align*}
 \mathfrak s_{\rm ph}(R L'w,Rv)
 &= -\dd^2H'[w,v]\\
 &=\mathfrak s_{\rm ph}(DX_{H_{\rm ph}} Rw,Rv)
   +\mathfrak s_{\rm ph}(R e_{\rm rot},D^2\Psi[w,v]).
\end{align*}
The first line follows by reading off the Hessian in \eqref{nf}.
In the second we used Proposition~\ref{prop:embed}. Differentiating
$\mathfrak s_{\rm ph}(R e_{\rm rot},Rv)=\mathfrak s(e_{\rm rot},v)$
in direction $w$, keeping the two argument vectors fixed, replaces
the last term by $-\mathfrak s_{\rm ph}(\dot R w,Rv)$. Here
$\dot Rw=D^2\Psi[e_{\rm rot},w]$. Since the differential on the energy
space agrees with the high-regularity one on their common domain,
and the test images are dense, this proves
\begin{equation}\label{variation-conj}
 \dot R w+R L'w=DX_{H_{\rm ph}} Rw
\end{equation}
in the physical energy space. The unbounded diagonal only acts on
vectors in its domain in this calculation.

\subsection{An exact equation at the limit}
Let $\LL_{1,*}=-\ii\partial_{\w_*}+A_*$. The next lemma uses the
slack in the finite-box estimates to pass from varying approximate
inverses to a single exact solution.

\begin{lemma}\label{lem:corrector}
On $E_{\rm o}$ there is a matrix of columns $X(\theta)$ of single-index
momentum satisfying
\begin{equation}\label{exact}
 \LL_{1,*}X=-f,\qquad
 |X|_{s_\infty/2,1}^{\bL}\le C\mu^{1.98}.
\end{equation}
The equation holds classically on every strictly narrower strip.
\end{lemma}
\begin{proof}
Use one column at a time and write $g=-f$ in the relabeled indices.
Denote by $K_\infty$ the matrix \eqref{K} at the limiting
coefficients, and by $K_{m,N_m}$ its step-$m$ counterpart compressed
to the box of radius $N_m$. Below we write $K_{\infty,N_m}$ for the
corresponding limiting compression. By \eqref{limit-tail} and the
linear dependence of the time diagonal on $\w$,
\[
 [K_{\infty,N_m}-K_{m,N_m}]_{s_\infty}^{\bL}
          \le C N_m e^{-1.69 L_m}.
\]
The inverse of $K_{m,N_m}$ has norm at most $E_m$ here by \eqref{inv},
since $s_m-2\sigma_m\ge s_\infty$. A Neumann series in the algebra of
Lipschitz families at $s_\infty$ gives
$[K_{\infty,N_m}^{-1}]_{s_\infty}^{\bL}\le 2E_m$.
There are no new exclusions. Extend
$u_m=K_{\infty,N_m}^{-1}\Pi_{N_m} g$ by zero. A weighted column sum and the
ratio of the half-weights on the box give
\[
 |u_m|_{s_\infty,1}^{\bL}
     \le C(1+N_m)^{1/2} E_m |g|_{s_\infty,1}^{\bL}.
\]
The residual $r_m=g-K_\infty u_m$ vanishes on the entire box. Off the box
only the source and the convolution occur. Hence by
Lemma~\ref{lem:matrix}, with $s'=s_\infty/2$,
\[
 |r_m|_{s',1}^{\bL}\le C e^{-s'N_m}
  \big(|g|_{s_\infty,1}^{\bL}
           +|b_*|_{s_\infty,-}^{\bL}|u_m|_{s_\infty,1}^{\bL}\big).
\]
On the next box,
\[
 u_{m+1}-u_m=K_{\infty,N_{m+1}}^{-1}\Pi_{N_{m+1}} r_m .
\]
This equality uses the same limiting matrix in both compressions.
Because $N_{m+1}\le7N_m$, the polynomial factors and
$E_{m+1}E_m$ are bounded by $C\exp(s'N_m/2)$ for $L$ sufficiently
large. Thus the differences are summable at $s'$ with sum bounded
by $C|g|_{s_\infty,1}^{\bL}$. For $u_0$ the bound is at most
$C e^{0.02L}|g|_{s_\infty,1}^{\bL}$ by \eqref{cost}.
Together with \eqref{fsize} this proves the stated norm bound.
The diagonal grows at most linearly in the lattice index, so passing
to the limit on a strictly smaller strip proves \eqref{exact}.
\end{proof}

\subsection{Separation of the shear}
All real and imaginary parts of matrices below are taken entrywise.
For $X$ as in Lemma~\ref{lem:corrector}, introduce
\begin{equation}\label{shear}
 w=\zeta-X\eta,\qquad
 \alpha=a-2\operatorname{Im}(X^*w)-\operatorname{Im}(X^*X)\eta .
\end{equation}
Both this transformation and its inverse are bounded on the tangent
energy coordinates. In fact the columns of $X$ are exponentially
localized in space. To check symplecticity, use the pairing on two
vectors with components $(a_j,\eta_j,\zeta_j)$, $j=1,2$,
\[
 \eta_1^\tr a_2-\eta_2^\tr a_1-2\operatorname{Im}(\zeta_1^*\zeta_2).
\]
Substitute $\zeta_j=w_j+X\eta_j$ and
$a_j=\alpha_j+2\operatorname{Im}(X^*w_j)+
\operatorname{Im}(X^*X)\eta_j$. The two cross terms cancel and the
terms quadratic in the actions cancel because
$\operatorname{Im}(X^*X)$ is skew-symmetric.

Equation \eqref{exact} reads $\ii\dot X=A_*X+f$. It follows that
$\ii\dot w=A_* w$, and
\[
 \frac{\dd}{\dd t}(X^*w)=\ii f^* w,\qquad
 \frac{\dd}{\dd t}(X^*X)=\ii(f^*X-X^*f).
\]
Substitution into \eqref{tri-var} gives
\begin{equation}\label{sheared}
 \dot\eta=0,\qquad \ii\dot w=A_*w,\qquad
 \dot\alpha=D_{\rm eff}(\theta+\w_*t)\eta,\qquad
 D_{\rm eff}=D+\Re(f^*X+X^* f).
\end{equation}
The last matrix is real symmetric and analytic on a fixed strip. Put
$\mathcal T=[D_{\rm eff}]_\theta$. By \eqref{dc} at the limit, the
equation $\partial_{\w_*}Y=D_{\rm eff}-\mathcal T$ has a real
symmetric zero-mean analytic solution on a smaller strip. This follows
entrywise by division of the nonzero Fourier modes. The bounded
symplectic shear $\alpha'=\alpha-Y(\theta+\w_*t)\eta$ reduces its
equation to $\dot\alpha'=\mathcal T\eta$.

\begin{proposition}[The mean shear is nondegenerate]\label{prop:twist}
Let $D_\rho=\diag(\rho_a^{-1})$ and $\mathbf e=(1,\ldots,1)^\tr$.
Uniformly on the final parameter set,
\begin{equation}\label{twist}
 \mathcal T=\frac{3\ve}{4}\,
     D_\rho(2\mathbf e\mathbf e^\tr-I_n)D_\rho+O(\mu^{3.39}).
\end{equation}
In particular $|\mathcal T\eta|\ge c\ve|\eta|$ for all real $\eta$
and small enough $\ve$.
\end{proposition}
\begin{proof}
By \eqref{fsize} and \eqref{exact} the change in the mean caused by the
corrector is $O(\mu^{3.98})$. The coefficient of $y^2$ in \eqref{nf}
belongs to the high part. Thus \eqref{Qlimit} and the positive lower
bound on the radius allow the replacement of $D$ by the initial
action Hessian with error $O(\mu^{3.39})$. At $z=0$ put
$b_a(y)=\sqrt{2(I_a+y_a)/\rho_a}$. Then
$u(\theta,y,0,0;x)=\sum_a b_a(y)\cos(p_a\cdot x-\theta_a)$.
In the independent angles the fourth moment of each cosine is $3/8$
and the product of two distinct second moments is $1/4$. The averaged quartic potential equals
\[
 \frac{3\ve}{8}\sum_a\frac{(I_a+y_a)^2}{\rho_a^2}
 +\frac{3\ve}{2}\sum_{a<b}
            \frac{(I_a+y_a)(I_b+y_b)}{\rho_a\rho_b}.
\]
Taking its Hessian proves \eqref{twist}. The middle matrix has
eigenvalues $2n-1$ and $-1$, and $D_\rho$ and its inverse are
uniformly bounded. The remainder is $o(\ve)$.
\end{proof}

\subsection{Normal evolution in the energy norm}
Both homogeneous normal equations \eqref{evenfinal} and
\eqref{sheared} have the form $\ii\dot z=(\Omega+B(t))z$ with real
diagonal $\Omega$, $B(t)=B(t)^*$, and a uniform finite minus norm on
a fixed strip. Their propagators $V(t,s)$ are unitary on $\ell^2$.
Indeed the interaction representation with $e^{\ii\Omega t}$ has
a strongly continuous bounded self-adjoint coefficient. Picard
iteration gives a two-sided evolution and conservation of $\|z\|_0$
follows by differentiation there. The diagonal group is also
isometric on $h^p$, and Lemma~\ref{lem:matrix} gives invariance of
each fixed $h^p$, first with a bound on bounded time intervals.

Let $D_2=\diag(\av j^2)$. For all spatial indices,
\[
 \frac{|\av i^2-\av j^2|}{\sqrt{\av i\av j}}
 \le |i-j|\left(\sqrt{\av i/\av j}+\sqrt{\av j/\av i}\right)
 \le C|i-j|(1+|i-j|)^{1/2}.
\]
By the Schur test and \eqref{minus} this gives
$\|[D_2,B(t)]\|_{\ell^2\to\ell^2}\le C$. Using $[D_2,\Omega]=0$,
we obtain by variation of constants
\[
 D_2 V(t,s)z=V(t,s)D_2z-
  \ii\int_s^t V(t,r)[D_2,B(r)]V(r,s)z\,\dd r .
\]
This is first justified for smooth data and then for $z\in h^2$
by density. Its norm is bounded by $\|z\|_2+C|t-s|\|z\|_0$.
Interpolating the $\ell^2$ and $h^2$ bounds for the weighted
Hilbert scale gives
\begin{equation}\label{normale}
 \|V(t,s)\|_{h^{1/2}\to h^{1/2}}\le C(1+|t-s|)^{1/4}.
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The odd evolution is conjugate by bounded time-dependent changes,
with uniformly bounded inverses, to the direct sum of the normal
flow in \eqref{normale} and
\[
 (\alpha',\eta)\longmapsto(\alpha'+(t-s)\mathcal T\eta,\eta).
\]
The even evolution satisfies \eqref{normale} in its transformed
coordinates. The change \eqref{evenfreq} is equivalent to the energy
norm for fixed $\ve>0$, with equivalence constants allowed to depend
on $\ve$ because of the constant mode. Hence the upper bound in \eqref{linearbound} follows. Moreover Proposition~\ref{prop:twist} applied to a pure
action vector gives
\begin{equation}\label{sharp}
 c_\ve(1+|t-s|)\le\|\tuv(t,s)\|_{\mathcal L(\ho)}
                 \le C_\ve(1+|t-s|).
\end{equation}
This lower bound concerns the operator norm. Individual variations,
including tangential phase shifts, may stay bounded.

For completeness these calculations identify the Cauchy evolution
of the original PDE. The map $u\mapsto u^3$ is analytic from
$H^1(\TT^2)$ to $L^2$ by the embedding into $L^6$ and H\"older's
inequality. The linear wave group, including its constant mode, is
bounded on bounded time intervals in $\ho$. The Duhamel integral
equation is a contraction on a sufficiently short time interval for
initial data in a bounded ball. Its derivative in the solution
variable has norm smaller than one there, so differentiation in
initial data gives the variational equation. One can cover any finite
interval along the bounded torus by such intervals. Equivalently
\eqref{var} has a unique global linear evolution by the same integral
equation. Its smooth potential preserves higher regularity on bounded
intervals. Identity \eqref{variation-conj} and the even conjugacy
therefore identify the evolution first on smooth data and then on
$\ho$ by density. This step uses both parities of perturbations.

Now $\tuv(t,0)^{-1}=\tuv(0,t)$. The upper bound at both time orders
sandwiches the norm of each nonzero variation between
$C_\ve^{-1}(1+|t|)^{-1}\|v_{\rm in}\|$ and
$C_\ve(1+|t|)\|v_{\rm in}\|$. Dividing the logarithm by $|t|$
proves the stated limits. Finally let $\Xi_\ve$ be the preimage of
$E$ under $\xi\mapsto\rho$. The two rounds of parameter exclusions
cost at most $C\gamma=2C/|\log\ve|$ before this bi-Lipschitz change.
The estimates and the embedding on $E_{\rm o}$ restrict to $E$.
This proves all claims.
\end{proof}

\begin{corollary}[One selected wave]\label{cor:one}
For $n=1$, $S=\{(1,0)\}$, the same conclusions hold with a periodic
orbit, with the one-dimensional version of the measure estimate.
\end{corollary}
\begin{proof}
Adjoin an independent cyclic canonical pair $(\theta_2,y_2)$ with
Hamiltonian $\rho_2y_2$, $\rho_2\in[\sqrt2,\sqrt3]$. Use the second
column $e_2$ in the momentum map for the extended translation action.
Only $e_1$ is removed from the odd normal set. Both $\pm e_2$
are ordinary normal modes with frequency one. There is no wave
amplitude in the auxiliary degree of freedom. In particular
$m_0^2=3a_1^2/2$ in \eqref{evenfreq}.

The estimates above for $n=2$ apply with the following explicit
observations. The initial perturbation is independent of the
auxiliary pair and \eqref{coeff} holds using only $I_1$. In the
ray comparison the only exceptional normal is $-e_1$. Choose
$c=(1/4,1/4)$. Independence of the second angle implies that mixed
coefficients vanish unless $i_2=j_2$, single coefficients unless
$i_2=0$, and pair coefficients unless $i_2+j_2=0$. The finite
matrix $K_N$ is block diagonal in the second spatial coordinate,
and $T_N$ preserves the two such coordinates separately. All
cutoffs and the exterior Neumann series preserve the indicated
supports. Scalar inversions, brackets and projections preserve
independence of the auxiliary pair, and the generators act as the
identity on that pair at the level of their flows. The only term
depending on $y_2$ thus remains $\rho_2y_2$. This verifies all steps
for the extended problem without taking the square root of a
vanishing action. The Hessian calculation is made only in the
physical action, giving $3\ve/(4\rho_1^2)+o(\ve)$.

Choose one fixed value of $\rho_2$ by Fubini for which the excluded
length in the $\rho_1$ interval is at most $C\gamma$. This slice is
compact on the retained set and inherits the two-point estimates.
The single frequency stays above one by \eqref{approx}, so the
one-dimensional Diophantine inequality holds with exponent $16$.
Dropping the independent pair gives the asserted physical orbit and
its variational bounds.
\end{proof}

\section*{Declaration of Generative AI Use}

During the preparation of this manuscript, the author used
ChatGPT (OpenAI) to assist with mathematical discussions,
explore possible approaches to certain proofs, and improve
the clarity and presentation of the manuscript.
All mathematical arguments, calculations, and proofs have
been independently verified by the author.
The author takes full responsibility for the accuracy,
originality, and scientific integrity of the manuscript.

\end{document}